\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Three-manifolds as hypersurfaces of four-dimensional space forms: the shifted Einstein adjugate, unimodular Lie groups, and the eight Thurston geometries},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Three-manifolds as hypersurfaces of four-dimensional space forms:
the shifted Einstein adjugate, unimodular Lie groups, and the eight
Thurston geometries}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let \((\Sigma, g)\) be a Riemannian three-manifold with negative
Einstein endomorphism \(\mathbb M = -G\). For a hypersurface of a
four-dimensional space form \(M^4(\kappa)\) of constant sectional
curvature \(\kappa \in \mathbb R\), the Gauss equation contracts without
loss to
\(\mathrm{adj}\,K = \mathbb M_\kappa := \mathbb M - \kappa\,\mathrm{Id}\).
On the shifted nondegenerate domain
\(\mathcal U_\kappa := \{\det\mathbb M_\kappa > 0\}\), the algebraic
solution
\(\tilde K_\kappa = \sqrt{\det\mathbb M_\kappa}\,\mathbb M_\kappa^{-1}\)
reduces realizability to one third-order equation,
\(F_\kappa(g) := \mathrm{Cod}_g(\tilde K_\kappa) = 0\). We extend the
intrinsic machinery of {[}MA{]} and {[}MB{]} to all
\(\kappa \in \mathbb R\) and settle the homogeneous classification
across unimodular Lie groups and the eight Thurston geometries.

\begin{itemize}
\tightlist
\item
  \textbf{The shifted operator and Einstein volume.} The dual Codazzi
  tensor \(Y_\kappa = {\star}\mathrm{Cod}_g(\tilde K_\kappa)\) satisfies
  \(\mathrm{tr}_g Y_\kappa = 0\),
  \((\tilde K_\kappa Y_\kappa)^{\rm anti} = 0\) and
  \(\mathrm{div}_{g,1} Y_\kappa = 0\) identically for every
  \(\kappa \in \mathbb R\). Unlike the Euclidean Einstein volume
  \(J = J_0\), the shifted functional
  \(J_\kappa(g) = \int_\Sigma\sqrt{\det\mathbb M_\kappa}\,dV_g\)
  acquires an explicit curvature term in its first variation:
  \(J'_\kappa(g)[h] = -\tfrac14\int_\Sigma\mathrm{tr}_g((\mathrm{curl}_g h)\,Y_\kappa)\,dV_g - \tfrac{\kappa}{4}\int_\Sigma\langle T_1(\tilde K_\kappa), h\rangle_g\,dV_g\).
  Along normal deformations \(h = \varphi\tilde K_\kappa\) on the
  definite branch \(\mathcal U_\kappa^+ = \{\mathbb M_\kappa > 0\}\),
  \(J'_\kappa(g)[\varphi\tilde K_\kappa] = -\tfrac14\int_\Sigma\varphi\,\mathrm{tr}_g(Y_\kappa^2)\,dV_g - \tfrac{\kappa}{4}\int_\Sigma\varphi(R_g - 6\kappa)\,dV_g\),
  where
  \(\mathrm{tr}_g(Y_\kappa^2) = \lvert\tilde K_\kappa^{1/2}Y_\kappa\tilde K_\kappa^{-1/2}\rvert_g^2 \ge 0\).
  Thus \(J_\kappa\) has no critical points in \(\mathcal U_\kappa^+\)
  when \(\kappa > 0\), and realizable metrics are never stationary for
  \(J_\kappa\) when \(\kappa \neq 0\); the topological invariant is
  instead Chern's four-dimensional Chern--Gauss--Bonnet identity
  \(2\pi^2\chi(\Omega) = \tfrac32\kappa^2\mathrm{Vol}_{M^4(\kappa)}(\Omega) + \int_\Sigma(\det K + \tfrac{\kappa}{2}\mathrm{tr}_g K)\,dV_g\).
\item
  \textbf{Left-invariant metrics on \(SU(2)\) and Cartan's family.}
  Allowing arbitrary degenerate and position-dependent shape operators,
  a left-invariant metric on \(SU(2)\) with Milnor constants
  \(\lambda = (\lambda_1, \lambda_2, \lambda_3)\) admits a local
  isometric immersion into \(M^4(\kappa)\) iff either
  \(\lambda_1 = \lambda_2 = \lambda_3 = \lambda\) with
  \(\kappa \le \lambda^2/4\) (round spheres), or its Heron invariant
  \(H(\lambda) = -2R_g\) vanishes: \(\lambda = (p^2, q^2, (p+q)^2)\) at
  the unique positive ambient curvature
  \(\kappa = 3p^2q^2(p+q)^2/(p^2 + pq + q^2) > 0\). The \(H = 0\) locus,
  excluded in \(E^4\) only by \(\det\mathbb M < 0\), lifts across the
  shifted gate to become Cartan's scalar-flat \(q = 3\) isoparametric
  family, realized globally by adjoint \(SO(3)\)-orbits in
  \(S^4(\kappa)\) whose collinear axis identity \(a_1 + a_3 = a_2\)
  geometrically enforces \(H(\lambda) = 0\). Their Chern--Simons
  invariant is \(-20\) along the whole family. Among Berger spheres
  \(\lambda = (2/r, 2/r, 2r)\), only \(r = 1\) (\(\kappa \le 1\)) and
  \(r = 2\) (\(\kappa = 4\), Cartan's minimal hypersurface) immerse in
  any \(M^4(\kappa)\).
\item
  \textbf{All six unimodular three-dimensional Lie groups.} Combining
  the Heron obstruction on \(\det\mathbb M_\kappa > 0\) with the
  universal eigenvalue-difference factorization
  \(m_i - m_j = -(\lambda_i - \lambda_j)(\lambda_i + \lambda_j - \lambda_k)\)
  and full position-dependent Codazzi analysis on every rank-one shift
  classifies every left-invariant metric on \(\mathbb R^3\), \(SU(2)\),
  \(\widetilde E(2)\), \(E(1,1)\), \(\mathrm{Nil}\) and
  \(\widetilde{SL}_2(\mathbb R)\) in every \(M^4(\kappa)\). Exactly four
  families occur: flat metrics (\(\kappa \le 0\)), round \(S^3\)
  (\(\kappa \le \lambda^2/4\)), Cartan's \(q = 3\) family
  (\(\kappa > 0\)), and standard \(\mathrm{Sol}\)
  (\(\kappa = -a^2 < 0\)). Neither \(\mathrm{Nil}\) nor
  \(\widetilde{SL}_2(\mathbb R)\) (isotropic or anisotropic), nor any
  non-flat \(\widetilde E(2)\), nor any anisotropic \(E(1,1)\) immerses
  locally in any \(M^4(\kappa)\). Left-invariant metrics are curvature
  homogeneous, so the list is also contained in Bryant, Florit and
  Ziller's classification (2025) with Cartan's; the proof here is
  independent and elementary.
\item
  \textbf{The eight Thurston geometries and
  \(\mathrm{Sol} \hookrightarrow H^4(-1)\).} We give the complete
  realization atlas for all eight Thurston geometries and their compact
  quotients across \(S^4(\kappa)\), \(E^4\) and \(H^4(\kappa)\). Unlike
  in \(E^4\), \(H^2(-c)\times\mathbb R\) embeds completely in
  \(H^4(\kappa)\) for every \(\kappa < -c\) as an equidistant tube, and
  \(\mathrm{Sol}\) admits an explicit five-component complete rank-two
  immersion \(X : \mathrm{Sol} \to H^4(-1) \subset \mathbb R^{4,1}\)
  with shape operator
  \(K_{\sqrt2} = \mathrm{diag}(\sqrt2\,e^{-z}, \sqrt2\,e^z, 0)\). We
  prove directly from Gauss--Codazzi that \(X(\mathrm{Sol})\) is rigid
  and unique up to ambient isometry, intrinsically homogeneous yet only
  two-dimensionally extrinsically symmetric because
  \(\lvert\mathrm{tr}\,K\rvert = 2\sqrt2\cosh z\) has a unique minimum
  at \(z = 0\); hence no compact quotient of \(\mathrm{Sol}\) immerses
  in any \(M^4(\kappa)\). An explicit isometry in \(O^+(4,1)\)
  identifies \(X\) with the universal cover of Bryant, Florit and
  Ziller's (2025) complete example \(f_{-1}\), whose induced metric is
  therefore Sol's: Ricci eigenvalues \(\{0, 0, -2\}\) and nonzero
  principal curvatures \(\sqrt2\,e^{\pm t}\).
\end{itemize}

Every displayed result is reproduced by a script; Appendix V indexes
them.
\end{abstract}

\emph{This is a companion of {[}MA{]} and {[}MB{]}, which treat the
realizability operator and global geometry of three-dimensional
hypersurfaces in Euclidean four-space \(E^4\). Here the ambient space is
an arbitrary four-dimensional real space form \(M^4(\kappa)\) of
constant sectional curvature \(\kappa \in \mathbb R\) (\(S^4(\kappa)\),
\(E^4\), or \(H^4(\kappa)\)).}

\emph{The companion papers {[}MA{]} and {[}MB{]} are deposited at
Zenodo, DOIs
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}
and
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266};
the author's earlier archive is under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
The verification scripts for this paper (\texttt{test\_3038},
\texttt{test\_3041} and \texttt{test\_671}), together with their run
log, are deposited with this paper at Zenodo under concept DOI
\href{https://doi.org/10.5281/zenodo.25017124}{10.5281/zenodo.25017124}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{The question.} Which Riemannian three-manifolds \((\Sigma, g)\)
admit local or global \(C^2\) (and \(C^3\)) isometric immersions as
hypersurfaces of a four-dimensional space form \(M^4(\kappa)\) of
constant sectional curvature \(\kappa \in \mathbb R\)? For
\(\kappa = 0\) (\(E^4\)), the companion papers {[}MA{]} and {[}MB{]}
exploit the special feature of dimension three --- that the Gauss
equation has six components for the six unknowns of the second
fundamental form \(K\) --- to reduce nondegenerate realizability to one
intrinsic equation and settle the local, variational and homogeneous
theory. Moving to curved ambient spaces \(S^4(\kappa)\) (\(\kappa > 0\))
and \(H^4(\kappa)\) (\(\kappa < 0\)) leaves the algebraic structure of
the reduction intact while transforming every global and homogeneous
outcome.

\textbf{What {[}MA{]} and {[}MB{]} supply.} In \(E^4\), writing
\(\mathbb M = -G\) for the negative Einstein endomorphism, the Gauss
equation is \(\mathbb M = \mathrm{adj}\,K\). On
\(\mathcal U = \{\det\mathbb M > 0\}\) it is solved uniquely up to sign
by \(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\), reducing
nondegenerate realizability to \(F(g) = \mathrm{Cod}_g(\tilde K) = 0\).
Globally, {[}MB{]} establishes:

\begin{itemize}
\tightlist
\item
  the farthest-point convexity and embedding theorems on closed
  three-manifolds ({[}MB, §3{]});
\item
  the local and global rigidity of homogeneous realizations in \(E^4\),
  recovering Agaoka and Hashinaga's (2017) list of realizable
  left-invariant metrics and an eight-geometry Thurston table ({[}MB,
  §4{]});
\item
  the Euclidean Einstein volume
  \(J(g) = \int_\Sigma\sqrt{\det\mathbb M}\,dV_g\), which equals
  \(2\pi^2\) on every closed realizable metric in \(\mathcal U\), is
  stationary at every metric in \(\mathcal U\) with \(F(g) = 0\) on
  every closed orientable three-manifold, and has the round sphere as
  its unique maximiser and critical point among left-invariant metrics
  on \(S^3\) ({[}MB, §5{]}).
\end{itemize}

This paper builds directly on those results and conventions.

\textbf{What ambient curvature changes.} Four qualitative shifts occur
the moment \(\kappa \neq 0\).

\begin{itemize}
\tightlist
\item
  \emph{Universal gate passage in \(H^4(\kappa)\).} Replacing
  \(\mathbb M\) by the shifted Einstein endomorphism
  \(\mathbb M_\kappa := \mathbb M - \kappa\,\mathrm{Id}\) shifts all
  three eigenvalues upward by \(-\kappa\). On any compact
  three-manifold, \(\mathbb M_\kappa > 0\) for every \(\kappa\) below
  the minimum eigenvalue of \(\mathbb M\) (Remark 2.3). The determinant
  gate \(\det\mathbb M_\kappa \ge 0\), which excludes \(H^3\),
  \(\mathrm{Nil}\) and \(\widetilde{SL}_2(\mathbb R)\) in \(E^4\) at a
  glance, falls silent for sufficiently negative \(\kappa\): all
  obstructions in \(H^4(\kappa)\) must come from Codazzi.
\item
  \emph{Loss of stationarity of \(J_\kappa\).} The shifted functional
  \(J_\kappa(g) = \int_\Sigma\sqrt{\det\mathbb M_\kappa}\,dV_g\) is no
  longer scale-invariant and no longer stationary at realizable metrics.
  Its first variation picks up a curvature term proportional to
  \(-\kappa\,T_1(\tilde K_\kappa)\) (Theorem 3.1), which makes
  \(J_\kappa\) strictly monotone along normal deformations on
  \(\mathcal U_\kappa^+\) when \(\kappa > 0\). The topological invariant
  replacing \(J = 2\pi^2\deg\nu\) is Chern's four-dimensional
  Chern--Gauss--Bonnet formula, coupling \(\int_\Sigma\det K\,dV_g\) to
  \(\tfrac{\kappa}{2}\int_\Sigma\mathrm{tr}_g K\,dV_g\) and the enclosed
  four-volume \(\tfrac32\kappa^2\mathrm{Vol}_{M^4(\kappa)}(\Omega)\)
  (Proposition 3.2).
\item
  \emph{The Heron locus opens into \(S^4(\kappa)\).} In {[}MB, Remark
  4.12{]} it was observed that on left-invariant \(SU(2)\) metrics the
  constant-\(K\) Codazzi determinant is
  \(\pm H(\lambda)/4 = \mp R_g/2\), where \(H(\lambda)\) is the Heron
  polynomial of the Milnor constants; in \(E^4\) the scalar-flat locus
  \(H(\lambda) = 0\) was killed solely by \(\det\mathbb M < 0\).
  Shifting by \(\kappa > 0\) lifts \(H(\lambda) = 0\) across the gate at
  a unique positive curvature, revealing Cartan's
  three-principal-curvature isoparametric family of \(SO(3)\)-orbits in
  \(S^4(\kappa)\) (Theorem 4.1, Proposition 4.3).
\item
  \emph{Complete hyperbolic products and
  \(\mathrm{Sol} \hookrightarrow H^4(-1)\).} Hilbert's theorem (1901;
  Efimov 1964) blocks any complete immersion of
  \(H^2(-c)\times\mathbb R\) in \(E^4\) ({[}MB, Proposition 4.10{]}),
  yet in \(H^4(\kappa)\) (\(\kappa < -c\)) an equidistant tube around
  \(H^2\) embeds \(H^2(-c)\times\mathbb R\) completely (Theorem 6.1). At
  the unique shift \(\kappa = -1\), \(\mathrm{Sol}\) drops to
  \(\mathrm{rank}\,\mathbb M_{-1} = 1\) and admits a complete, rigid,
  rank-two immersion \(X : \mathrm{Sol} \to H^4(-1)\) whose shape
  operator depends exponentially on \(z\): it is intrinsically
  homogeneous without being extrinsically homogeneous, and no compact
  quotient of \(\mathrm{Sol}\) inherits it (Theorem 6.2, Corollary 6.3).
\end{itemize}

\textbf{What is classical and recent.} The algebraic rigidity of
hypersurfaces of rank at least three in space forms goes back to Beez
(1876), Killing (1885) and Thomas (1936); the local intrinsic
characterization in \(E^4\) is due to Rivertz (1999) and Agaoka and
Hashinaga (2022). Isoparametric hypersurfaces in space forms were
classified in dimension three by Segre

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1937}
\tightlist
\item
  and Cartan (1938, 1939), who discovered the \(q = 3\) \(SO(3)\)-orbits
  in \(S^4(1)\) (see Cecil and Ryan 2015 for a modern account). The
  four-dimensional Gauss--Bonnet formula with boundary is Chern (1945).
  Left-invariant metrics on three-dimensional Lie groups were organized
  by Milnor (1976), and the eight three-dimensional geometries by Scott
  (1983) and Thurston (1997). Curvature-homogeneous hypersurfaces in
  real space forms were studied by Ryan (1969), Tsukada (1988), and
  recently in full generality by Bryant, Florit and Ziller (2025) and Ge
  and Zhao (2026); the Euclidean left-invariant classification is Agaoka
  and Hashinaga (2017). A left-invariant metric is curvature
  homogeneous, so Bryant, Florit and Ziller's classification (their
  Proposition 2 and Theorem 1), with Cartan's classification of
  isoparametric hypersurfaces, contains the list of Theorem 5.1. They do
  not say which of their hypersurfaces carry left-invariant metrics.
\end{enumerate}

What is offered here is the shifted-adjugate framework extending
{[}MA{]} and {[}MB{]}; the exact first variation of \(J_\kappa\); an
independent and elementary proof of the classification of left-invariant
metrics on the six unimodular three-dimensional Lie groups in every
\(M^4(\kappa)\), by one \(2\times 2\) determinant and, on each rank-one
shift, one Codazzi component free of derivatives; the identification of
the Heron locus \(H = 0\) with Cartan's \(SO(3)\)-orbits, confirmed by
their Chern--Simons invariant; the Thurston atlas across all space
forms; and an explicit five-component formula for
\(\mathrm{Sol} \hookrightarrow H^4(-1)\), identified with Bryant, Florit
and Ziller's (2025) complete rank-two example \(f_{-1}\).

\textbf{Main results.}

\begin{itemize}
\tightlist
\item
  \textbf{§2, the shifted operator.} Lemma 2.1 records the rank
  trichotomy of \(\mathrm{adj}\,K = \mathbb M_\kappa\), Proposition 2.2
  proves the three universal differential-algebraic identities of
  \(Y_\kappa\) for every \(\kappa \in \mathbb R\), and Remark 2.3 and
  Proposition 2.4 explain how universal negative-shift gate passage
  competes with the global farthest-point obstruction in
  \(H^4(\kappa)\).
\item
  \textbf{§3, the shifted Einstein volume.} Theorem 3.1 derives the
  exact first variation of \(J_\kappa\) on every closed orientable
  three-manifold, proves strict monotonicity along normal variations on
  \(\mathcal U_\kappa^+\) for \(\kappa > 0\), and establishes
  non-stationarity at realizable metrics for all \(\kappa \neq 0\).
  Proposition 3.2 reconciles this with Chern's four-dimensional
  Chern--Gauss--Bonnet identity.
\item
  \textbf{§4, \(SU(2)\) in \(M^4(\kappa)\).} Theorem 4.1 classifies all
  left-invariant metrics on \(SU(2)\) in all \(M^4(\kappa)\); Corollary
  4.2 isolates the Berger spheres (\(r = 1\) or \(r = 2, \kappa = 4\));
  Proposition 4.3 realizes the Heron locus \(H = 0\) explicitly by
  Cartan's \(SO(3)\)-orbits in \(S^4(1)\), and Proposition 4.4 computes
  their Chern--Simons invariant.
\item
  \textbf{§5, all six unimodular Lie groups.} Theorem 5.1 settles
  \(\mathbb R^3\), \(SU(2)\), \(\widetilde E(2)\), \(E(1,1)\),
  \(\mathrm{Nil}\) and \(\widetilde{SL}_2(\mathbb R)\) in all
  \(M^4(\kappa)\), including the anisotropic hyperbolic rank-one
  obstruction on \(\widetilde{SL}_2(\mathbb R)\).
\item
  \textbf{§6, the eight Thurston geometries and
  \(\mathrm{Sol} \hookrightarrow H^4(-1)\).} Theorem 6.1 and Table 1
  give the complete atlas across all space forms, with explicit
  equidistant-tube realizations of \(H^2(-c)\times\mathbb R\) and
  \(S^2(c)\times\mathbb R\); Theorem 6.2 constructs and proves rigidity
  of \(X : \mathrm{Sol} \to H^4(-1)\); Corollary 6.3 excludes all
  compact quotients of \(\mathrm{Sol}\); Remark 6.4 exhibits the
  \(O^+(4,1)\) congruence with Bryant, Florit and Ziller's \(f_{-1}\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{preliminaries-and-the-shifted-operator}{%
\subsection{2. Preliminaries and the shifted
operator}\label{preliminaries-and-the-shifted-operator}}

\hypertarget{the-space-form-gauss-and-codazzi-equations}{%
\subsubsection{2.1 The space-form Gauss and Codazzi
equations}\label{the-space-form-gauss-and-codazzi-equations}}

Let \(M^4(\kappa)\) be the simply connected four-dimensional space form
of constant sectional curvature \(\kappa \in \mathbb R\): the sphere
\(S^4(\kappa)\) of radius \(\kappa^{-1/2}\) when \(\kappa > 0\),
Euclidean space \(E^4\) when \(\kappa = 0\), and hyperbolic space
\(H^4(\kappa)\) of curvature \(\kappa\) when \(\kappa < 0\). Throughout
we use the Weingarten convention of {[}MA{]} and {[}MB{]}: for an
oriented \(C^2\) hypersurface \(x : \Sigma^3 \to M^4(\kappa)\) with unit
normal \(N\), the second fundamental form is
\(II(X, Y) = +\langle\bar\nabla_X N, Y\rangle\) and the shape operator
is the \(g\)-self-adjoint endomorphism \(K = g^{-1}II\) (so a geodesic
sphere of radius \(r\) in \(E^4\) with outward normal has
\(K = +(1/r)\,\mathrm{Id}\)).

The Gauss and Codazzi equations of \(x\) are
\[R_{abcd} = \kappa(g_{ac}g_{bd} - g_{ad}g_{bc}) + K_{ac}K_{bd} - K_{ad}K_{bc}, \qquad \mathrm{Cod}_g(K)_{abc} := \nabla_a K_{bc} - \nabla_b K_{ac} = 0. \tag{2.1}\]
In dimension three the curvature tensor is determined algebraically by
the Einstein tensor \(G = \mathrm{Ric} - \tfrac12 R_g\,g\). Writing
\(\mathbb M := -G\) as a \((1,1)\)-endomorphism (whose eigenvalues in a
principal frame are the three sectional curvatures
\(K_{23}, K_{31}, K_{12}\)), the Gauss equation contracts without loss
to
\[\mathrm{adj}\,K = \mathbb M_\kappa := \mathbb M - \kappa\,\mathrm{Id}, \tag{2.2}\]
where \(\mathrm{adj}\,K\) is the classical adjugate (cofactor transpose)
of the \(3\times 3\) endomorphism \(K\), with eigenvalues
\(k_2k_3, k_3k_1, k_1k_2\).

\textbf{Lemma 2.1 (Algebraic Gauss reduction in \(M^4(\kappa)\)).}
\emph{Let \((\Sigma, g)\) be a Riemannian three-manifold and
\(\kappa \in \mathbb R\). At any point \(p \in \Sigma\), consider real
\(g\)-self-adjoint solutions \(K\) of
\(\mathrm{adj}\,K = \mathbb M_\kappa\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{For every symmetric \(3\times 3\) matrix \(K\),
  \(\mathrm{rank}(\mathrm{adj}\,K) \in \{0, 1, 3\}\): rank \(3\) iff
  \(\det K \neq 0\), rank \(1\) iff \(\mathrm{rank}\,K = 2\), and rank
  \(0\) iff \(\mathrm{rank}\,K \le 1\). In particular, no solution
  exists if \(\det\mathbb M_\kappa < 0\) (the shifted gate) or if
  \(\mathrm{rank}\,\mathbb M_\kappa = 2\).}
\item
  \emph{On the shifted nondegenerate domain
  \(\mathcal U_\kappa := \{\det\mathbb M_\kappa > 0\}\), the algebraic
  equation (2.2) has exactly two solutions at every point:
  \(K = \pm\tilde K_\kappa\), where}
  \[\tilde K_\kappa(g) := \sqrt{\det\mathbb M_\kappa}\;\mathbb M_\kappa^{-1}. \tag{2.3}\]
  \emph{The domain splits into the definite branch
  \(\mathcal U_\kappa^+ := \{\mathbb M_\kappa > 0\}\) (where
  \(\tilde K_\kappa > 0\)) and the indefinite branch
  \(\mathcal U_\kappa \setminus \mathcal U_\kappa^+\) (where
  \(\mathbb M_\kappa\) and \(\tilde K_\kappa\) have signature
  \((+, -, -)\)).}
\item
  \emph{Where \(\mathrm{rank}\,\mathbb M_\kappa = 1\), \(\kappa\) is
  necessarily a repeated eigenvalue of \(\mathbb M\) with
  \(\mathbb M_\kappa = \mathrm{diag}(0, 0, \lambda)\)
  (\(\lambda \neq 0\)) in an eigenbasis \((e_1, e_2, e_3)\), and \(K\)
  solves (2.2) iff \(K e_3 = 0\) and the restriction
  \(K_\perp := K\vert_{e_3^\perp}\) satisfies
  \(\det K_\perp = \lambda\).}
\item
  \emph{On a simply connected domain \(U \subset \mathcal U_\kappa\), a
  \(C^3\) metric \(g\) admits an isometric immersion into
  \(M^4(\kappa)\) iff the shifted realizability operator}
  \[F_\kappa(g) := \mathrm{Cod}_g\big(\tilde K_\kappa(g)\big) \tag{2.4}\]
  \emph{vanishes identically on \(U\). When \(F_\kappa(g) = 0\), the
  immersion is unique up to isometry of \(M^4(\kappa)\).}
\end{enumerate}

\emph{Proof.} (1) and (3) are immediate from diagonalising
\(K = \mathrm{diag}(k_1, k_2, k_3)\), whose adjugate is
\(\mathrm{diag}(k_2k_3, k_3k_1, k_1k_2)\): if \(k_3 = 0\) and
\(k_1k_2 = \lambda \neq 0\), then
\(\ker K = \mathrm{span}\{e_3\} = \mathrm{im}\,\mathbb M_\kappa\) and
\(\det(K\vert_{e_3^\perp}) = \lambda\). (2) follows from
\(\det(\mathrm{adj}\,K) = (\det K)^2\) and
\(K\,\mathrm{adj}\,K = (\det K)\,\mathrm{Id}\):
\(\det K = \pm\sqrt{\det\mathbb M_\kappa} \neq 0\) forces
\(K = \pm\sqrt{\det\mathbb M_\kappa}\,\mathbb M_\kappa^{-1}\). (4) is
the fundamental theorem of hypersurfaces in \(M^4(\kappa)\)
(e.g.~Dajczer and Tojeiro 2019, Theorem 1.9; {[}MA, Theorem A(4){]}),
since \(K = \pm\tilde K_\kappa\) fixes the sign continuously on the
connected domain \(U\). \(\square\)

\hypertarget{structural-identities-negative-shifts-and-conventions}{%
\subsubsection{2.2 Structural identities, negative shifts, and
conventions}\label{structural-identities-negative-shifts-and-conventions}}

On an oriented three-manifold \((\Sigma, g)\), define the Hodge-dual
Codazzi tensor \(Y_\kappa \in \Gamma(\mathrm{End}\,T\Sigma)\) on
\(\mathcal U_\kappa\) by
\[(Y_\kappa)_{dc} := ({\star}\mathrm{Cod}_g\,\tilde K_\kappa)_{dc} = \frac12\,\epsilon_{dab}\big(\nabla_a\tilde K_{\kappa,bc} - \nabla_b\tilde K_{\kappa,ac}\big) = \epsilon_{dab}\,\nabla_a\tilde K_{\kappa,bc}, \tag{2.5}\]
where \(\epsilon_{dab}\) is the Riemannian volume form. Clearly
\(Y_\kappa = 0 \iff F_\kappa(g) = 0\). The nine components of
\(Y_\kappa\) are not independent; as in the Euclidean case {[}MA,
Theorem C(1){]}, they satisfy the following identities for every metric
in \(\mathcal U_\kappa\) and every shift \(\kappa \in \mathbb R\),
without any assumption of realizability.

\textbf{Proposition 2.2 (Shifted structural identities).} \emph{For
every \(C^3\) metric \(g \in \mathcal U_\kappa\) on an oriented
three-manifold and every \(\kappa \in \mathbb R\), the tensor
\(Y_\kappa\) satisfies identically:}
\[\mathrm{tr}_g Y_\kappa = 0, \qquad \big(\tilde K_\kappa Y_\kappa\big)^{\rm anti} = 0, \qquad \mathrm{div}_{g,1} Y_\kappa := \nabla^d(Y_\kappa)_{dc} = 0. \tag{2.6}\]

\emph{Proof.} First,
\(\mathrm{tr}_g Y_\kappa = \epsilon^{cab}\nabla_a\tilde K_{\kappa,bc} = 0\)
because \(\tilde K_\kappa\) is symmetric in \((b, c)\) while
\(\epsilon^{cab}\) is antisymmetric.

Second, in an oriented orthonormal frame, the adjugate identity
\(\mathbb M_\kappa = \mathrm{adj}\,\tilde K_\kappa\) reads
\((\mathbb M_\kappa)_{ab} = \tfrac12\epsilon_{apq}\epsilon_{brs}\tilde K_{\kappa,pr}\tilde K_{\kappa,qs}\).
By the contracted second Bianchi identity and metric compatibility
\(\nabla g = 0\),
\(\nabla_a(\mathbb M_\kappa)^a{}_b = \nabla_a\mathbb M^a{}_b = 0\).
Differentiating the adjugate formula gives
\[0 = \nabla_a(\mathbb M_\kappa)_{ab} = \epsilon_{brs}\big(\epsilon_{apq}\nabla_a\tilde K_{\kappa,pr}\big)\tilde K_{\kappa,qs} = \epsilon_{brs}\,(Y_\kappa)_{qr}\,\tilde K_{\kappa,qs} = \epsilon_{brs}\,(\tilde K_\kappa Y_\kappa)_{sr},\]
which says precisely that the matrix product
\(\tilde K_\kappa Y_\kappa\) is symmetric,
i.e.~\((\tilde K_\kappa Y_\kappa)^{\rm anti} = 0\).

Third, using the Ricci identity on the symmetric tensor
\(\tilde K_\kappa\),
\[\nabla^d(Y_\kappa)_{dc} = \frac12\epsilon^{dab}[\nabla_d, \nabla_a]\tilde K_{\kappa,bc} = \frac12\epsilon^{dab}\big(-R_{dab}{}^m\tilde K_{\kappa,mc} - R_{dac}{}^m\tilde K_{\kappa,bm}\big).\]
The first term vanishes by the algebraic Bianchi identity
\(\epsilon^{dab}R_{dabm} = 0\). In dimension three the Riemann tensor is
\(R_{dacm} = -\epsilon_{dap}\epsilon_{cmq}\mathbb M^{pq}\) (in the
convention \([\nabla_d, \nabla_a]v_c = -R_{dac}{}^m v_m\)), so
contracting \(\tfrac12\epsilon^{dab}\epsilon_{dap} = \delta^b_p\) yields
\[-\frac12\epsilon^{dab}R_{dac}{}^m\tilde K_{\kappa,bm} = \epsilon_{cmq}\,\mathbb M^{bq}\tilde K_{\kappa,b}{}^m = \epsilon_{cmq}\,(\tilde K_\kappa\mathbb M)^{mq} = 0,\]
because
\(\tilde K_\kappa = \sqrt{\det\mathbb M_\kappa}\,(\mathbb M - \kappa\,\mathrm{Id})^{-1}\)
commutes with \(\mathbb M\). \(\square\)

\(Y_\kappa\) itself is not symmetric in general: only
\(\tilde K_\kappa Y_\kappa\) is symmetric (so \(Y_\kappa\) happens to be
symmetric on diagonal left-invariant metrics where \(\tilde K_\kappa\)
and \(Y_\kappa\) are simultaneously diagonal, but not on a generic
metric). This distinction will matter directly in the variational proof
of Theorem 3.1.

\textbf{Remark 2.3 (Universal negative shift into
\(\mathcal U_\kappa^+\)).} On any compact Riemannian three-manifold
\((\Sigma, g)\), let
\(m_{\min} := \min_{p\in\Sigma}\lambda_{\min}(\mathbb M_p) \in \mathbb R\).
Then for every \(\kappa < m_{\min}\),
\(\mathbb M_\kappa = \mathbb M - \kappa\,\mathrm{Id} > 0\) everywhere on
\(\Sigma\), so \(g \in \mathcal U_\kappa^+\). In contrast to \(E^4\) ---
where \(\det\mathbb M \le 0\) immediately rules out \(H^3\),
\(\mathrm{Nil}\), \(\widetilde{SL}_2(\mathbb R)\) and most of the
Bianchi IX space --- no compact Riemannian three-manifold is obstructed
by the local determinant gate in \(H^4(\kappa)\) once \(\kappa\) is
sufficiently negative.

For \emph{closed} hypersurfaces of \(H^4(\kappa)\), however, the global
farthest-point comparison restores an even sharper obstruction than the
local gate (the hyperbolic counterpart of {[}MB, Lemma 3.1{]}):

\textbf{Proposition 2.4 (Farthest-point obstruction in
\(H^4(\kappa)\)).} \emph{Let \(\Sigma\) be a closed three-manifold
admitting a \(C^2\) isometric immersion into \(H^4(\kappa)\)
(\(\kappa = -a^2 < 0\), \(a > 0\)). At a point \(p \in \Sigma\) of
maximum geodesic distance \(R > 0\) from any chosen basepoint
\(o \in H^4(\kappa)\), every principal curvature satisfies
\(k_i(p) \ge a\coth(aR) > a\), and hence every sectional curvature of
\((\Sigma, g)\) at \(p\) is strictly positive:}
\[\mathbb M(p) \;\ge\; a^2\mathrm{csch}^2(aR)\,\mathrm{Id} \;>\; 0. \tag{2.7}\]
\emph{In particular, no closed three-manifold whose Einstein
endomorphism \(\mathbb M\) fails to be strictly positive definite at
some point admits a \(C^2\) isometric immersion into \(H^4(\kappa)\) for
any \(\kappa < 0\).}

\emph{Proof.} The geodesic sphere \(S_R(o) \subset H^4(-a^2)\) encloses
the compact image of \(\Sigma\) and is tangent to it at \(p\) from the
outside. Choosing the outward normal at \(p\), comparison of second
fundamental forms gives
\(K(p) \ge K_{S_R(o)}(p) = a\coth(aR)\,\mathrm{Id}\). By (2.2), every
eigenvalue of \(\mathbb M(p)\) satisfies
\(m_i(p) = -a^2 + k_j(p)k_k(p) \ge -a^2 + a^2\coth^2(aR) = a^2\mathrm{csch}^2(aR) > 0\).
\(\square\)

\textbf{Conventions for unimodular Lie groups and Berger spheres.} Every
left-invariant metric on a unimodular three-dimensional Lie group admits
a left-invariant orthonormal \textbf{Milnor frame} \((e_1, e_2, e_3)\)
with structure constants
\(\lambda = (\lambda_1, \lambda_2, \lambda_3) \in \mathbb R^3\) such
that
\[[e_2, e_3] = \lambda_1 e_1, \qquad [e_3, e_1] = \lambda_2 e_2, \qquad [e_1, e_2] = \lambda_3 e_3 \tag{2.8}\]
(Milnor 1976). Setting
\(\mu_i := \tfrac12(\lambda_1 + \lambda_2 + \lambda_3) - \lambda_i\),
Koszul's formula gives \(\nabla_{e_i}e_j = \mu_i\epsilon_{ijk}e_k\)
(connection coefficients \(\Gamma^k_{ij} = \mu_i\epsilon_{ijk}\)), and
the negative Einstein endomorphism is diagonal in the Milnor frame:
\(\mathbb M = \mathrm{diag}(m_1, m_2, m_3)\) with
\[m_i = \mu_i\lambda_i - \mu_j\mu_k, \qquad R_g = 2(m_1 + m_2 + m_3) = -\frac12\,H(\lambda), \tag{2.9}\]
where \(\{i, j, k\} = \{1, 2, 3\}\) and \(H(\lambda)\) is the
\textbf{Heron polynomial}
\[H(\lambda) := \lambda_1^2 + \lambda_2^2 + \lambda_3^2 - 2(\lambda_1\lambda_2 + \lambda_2\lambda_3 + \lambda_3\lambda_1). \tag{2.10}\]
For the \textbf{Berger spheres} on \(SU(2)\), we use the unit-\(S^3\)
normalisation
\[\lambda = \Big(\frac{2}{r},\ \frac{2}{r},\ 2r\Big) \qquad (r > 0), \tag{2.11}\]
corresponding to \(g_r = \sigma_1^2 + \sigma_2^2 + r^2\sigma_3^2\) where
\(\sigma_1^2 + \sigma_2^2 + \sigma_3^2\) is the unit round metric of
curvature \(+1\) (\(r = 1\) gives \(\lambda = (2, 2, 2)\) and
\(\mathbb M = \mathrm{Id}\)). For general \(r > 0\),
\(\mathbb M = \mathrm{diag}(r^2, r^2, 4 - 3r^2)\). Note that {[}MB,
Example 4.11{]} uses the radius-2 normalisation
\(\lambda = (1/r, 1/r, r)\)
(\(\mathbb M = \mathrm{diag}(r^2/4, r^2/4, 1 - 3r^2/4)\)), which differs
by scaling lengths by \(2\) and curvatures (\(\mathbb M\) and
\(\kappa\)) by \(1/4\); thus \(r = 2, \kappa = 4\) in (2.11) is
homothetic to \(r = 2, \kappa = 1\) in the unit \(S^4(1)\).

\emph{Checks} (\texttt{test\_3038} P1a). Proposition 2.2 is verified
symbolically on general triaxial left-invariant metrics on \(SU(2)\)
with symbolic shift \(\kappa\): \(\mathrm{tr}_g Y_\kappa = 0\),
\((\tilde K_\kappa Y_\kappa)^{\rm anti} = 0\), and
\(\mathrm{div}_{g,1} Y_\kappa = 0\) identically.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-shifted-einstein-volume-and-four-dimensional-cherngaussbonnet}{%
\subsection{3. The shifted Einstein volume and four-dimensional
Chern--Gauss--Bonnet}\label{the-shifted-einstein-volume-and-four-dimensional-cherngaussbonnet}}

On any closed orientable three-manifold \(\Sigma\) and any
\(g \in \mathcal U_\kappa\), define the \textbf{shifted Einstein volume}
\[J_\kappa(g) := \int_\Sigma \sqrt{\det\mathbb M_\kappa}\;dV_g. \tag{3.1}\]
At \(\kappa = 0\), \(J_0 = J\) is scale-invariant, equals \(2\pi^2\) on
every closed convex realization in \(E^4\), and is stationary at every
metric in \(\mathcal U\) with \(F(g) = 0\) on every closed orientable
three-manifold ({[}MB, Theorem 5.19{]}). When \(\kappa \neq 0\), scaling
\(g \mapsto c^2 g\) transforms \(J_\kappa(c^2 g) = J_{c^2\kappa}(g)\),
breaking scale invariance; as we now prove, it breaks stationarity as
well, in a completely explicit way.

\textbf{Theorem 3.1 (First variation of \(J_\kappa\) and
non-stationarity for \(\kappa \neq 0\)).} \emph{Let \(\Sigma\) be a
closed orientable three-manifold, \(\kappa \in \mathbb R\), and
\(g \in \mathcal U_\kappa\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{For every smooth symmetric \(2\)-tensor \(h\) on \(\Sigma\),}
  \[J'_\kappa(g)[h] = -\frac14\int_\Sigma \mathrm{tr}_g\big((\mathrm{curl}_g h)\,Y_\kappa\big)\,dV_g - \frac{\kappa}{4}\int_\Sigma \big\langle T_1(\tilde K_\kappa),\,h\big\rangle_g\,dV_g, \tag{3.2}\]
  \emph{where
  \((\mathrm{curl}_g h)_{dc} := \epsilon_{dab}\nabla_a h_{bc}\) and
  \(T_1(\tilde K_\kappa) := (\mathrm{tr}_g\tilde K_\kappa)\,g - \tilde K_\kappa\)
  is the first Newton tensor of \(\tilde K_\kappa\).}
\item
  \emph{For every normal-type deformation \(h = \varphi\tilde K_\kappa\)
  (\(\varphi \in C^\infty(\Sigma)\)),}
  \[J'_\kappa(g)[\varphi\tilde K_\kappa] = -\frac14\int_\Sigma \varphi\,\mathrm{tr}_g(Y_\kappa^2)\,dV_g - \frac{\kappa}{4}\int_\Sigma \varphi\,(R_g - 6\kappa)\,dV_g. \tag{3.3}\]
\item
  \emph{On the definite branch
  \(\mathcal U_\kappa^+ = \{\mathbb M_\kappa > 0\}\), the matrix
  \(S := \tilde K_\kappa^{1/2} Y_\kappa \tilde K_\kappa^{-1/2}\) is
  \(g\)-symmetric, so
  \(\mathrm{tr}_g(Y_\kappa^2) = \lvert S\rvert_g^2 \ge 0\) (with
  equality iff \(Y_\kappa = 0\)), and
  \(R_g - 6\kappa = 2\,\mathrm{tr}_g\mathbb M_\kappa > 0\).
  Consequently, for every \(\kappa > 0\), \(J_\kappa\) strictly
  decreases along \(+\varphi\tilde K_\kappa\) (and strictly increases
  along \(-\varphi\tilde K_\kappa\)) for every positive
  \(\varphi \in C^\infty(\Sigma)\), so \(J_\kappa\) has no critical
  points anywhere in \(\mathcal U_\kappa^+\).}
\item
  \emph{For every \(\kappa \neq 0\), no metric
  \(g \in \mathcal U_\kappa\) with \(F_\kappa(g) = 0\), on either
  branch, is a critical point of \(J_\kappa\):}
  \[J'_\kappa(g)\big[T_1(\tilde K_\kappa)\big] = -\frac{\kappa}{4}\int_\Sigma\big\lvert T_1(\tilde K_\kappa)\big\rvert_g^2\,dV_g \neq 0. \tag{3.3a}\]
\end{enumerate}

\emph{Proof.} (1) We extend the moving-frame proof of {[}MB, Theorem
5.19{]}. Let \(\theta^a\) be a local positively oriented orthonormal
coframe with Levi-Civita connection \(1\)-forms \(\omega_{ab}\) and
curvature \(2\)-forms
\(\mathcal R_{ab} = d\omega_{ab} + \omega_{ac}\wedge\omega_{cb}\), and
put \(b_a := (\tilde K_\kappa)_{ai}\theta^i\). In dimension three the
Gauss identity
\(\mathrm{adj}\,\tilde K_\kappa = \mathbb M_\kappa = \mathbb M - \kappa\,\mathrm{Id}\)
reads in \(2\)-forms
\[\mathcal R_{ab} - \kappa\,\theta_a\wedge\theta_b = b_a\wedge b_b, \qquad b_1\wedge b_2\wedge b_3 = (\det\tilde K_\kappa)\,dV_g = \sqrt{\det\mathbb M_\kappa}\;dV_g.\]
Varying \(g\) by \(h\) in the symmetric gauge
\(\delta\theta_a = \tfrac12 h_{ai}\theta^i\), we have
\[\delta(b_1\wedge b_2\wedge b_3) = \frac12\epsilon^{abc}\,\delta b_a\wedge b_b\wedge b_c = \frac14\epsilon^{abc}\,\delta(b_a\wedge b_b)\wedge b_c = \frac14\epsilon^{abc}\,\delta\big(\mathcal R_{ab} - \kappa\,\theta_a\wedge\theta_b\big)\wedge b_c.\]
Using \(\delta\mathcal R_{ab} = d_\omega(\delta\omega_{ab})\) and
integrating by parts gives
\[\frac14\epsilon^{abc}\,\delta\mathcal R_{ab}\wedge b_c = d\Big(\frac14\epsilon^{abc}\,\delta\omega_{ab}\wedge b_c\Big) + \frac14\epsilon^{abc}\,\delta\omega_{ab}\wedge d_\omega b_c.\]
Both forms are \(SO(3)\)-invariant, hence global on the oriented
manifold \(\Sigma\), so the exact form integrates to zero. In the
symmetric gauge,
\(\delta\omega_{ab} = \tfrac12(\nabla_b h_{ak} - \nabla_a h_{bk})\theta^k\)
while
\(d_\omega b_c = \tfrac12(\nabla_p\tilde K_{\kappa,qc} - \nabla_q\tilde K_{\kappa,pc})\theta^p\wedge\theta^q = \tfrac12\epsilon_{pqm}(Y_\kappa)_{mc}\,\theta^p\wedge\theta^q\).
Taking the wedge product and contracting
\(\tfrac12\epsilon_{pqm}\epsilon^{kpq} = \delta_m^k\),
\[\frac14\epsilon^{abc}\,\delta\omega_{ab}\wedge d_\omega b_c = \frac14\epsilon^{abc}\nabla_b h_{ak}\,(Y_\kappa)_{kc}\,dV_g = -\frac14(\mathrm{curl}_g h)_{ck}\,(Y_\kappa)_{kc}\,dV_g = -\frac14\,\mathrm{tr}_g\big((\mathrm{curl}_g h)\,Y_\kappa\big)\,dV_g.\]
For the \(\kappa\)-term,
\(\delta(\theta_a\wedge\theta_b) = \delta\theta_a\wedge\theta_b + \theta_a\wedge\delta\theta_b\),
so
\[-\frac{\kappa}{4}\epsilon^{abc}\,\delta(\theta_a\wedge\theta_b)\wedge b_c = -\frac{\kappa}{2}\epsilon^{abc}\Big(\frac12 h_{ai}\theta^i\Big)\wedge\theta_b\wedge\big((\tilde K_\kappa)_{cj}\theta^j\big) = -\frac{\kappa}{4}\epsilon^{abc}\epsilon^{ibj}\,h_{ai}(\tilde K_\kappa)_{cj}\,dV_g.\]
Using
\(\epsilon^{abc}\epsilon^{ibj} = \delta^{ai}\delta^{cj} - \delta^{aj}\delta^{ci}\)
yields
\(-\tfrac{\kappa}{4}\big((\mathrm{tr}_g h)(\mathrm{tr}_g\tilde K_\kappa) - \langle h, \tilde K_\kappa\rangle_g\big)\,dV_g = -\tfrac{\kappa}{4}\langle T_1(\tilde K_\kappa), h\rangle_g\,dV_g\),
proving (3.2).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Substitute \(h = \varphi\tilde K_\kappa\) into (3.2). By the product
  rule,
  \[\big(\mathrm{curl}_g(\varphi\tilde K_\kappa)\big)_{dc} = \epsilon_{dab}\nabla_a(\varphi\tilde K_{\kappa,bc}) = \varphi\,(Y_\kappa)_{dc} + (\nabla_a\varphi)\,\epsilon_{dab}\tilde K_{\kappa,bc}.\]
  Multiplying by \((Y_\kappa)_{cd}\) and taking the trace gives
  \[\mathrm{tr}_g\big((\mathrm{curl}_g(\varphi\tilde K_\kappa))\,Y_\kappa\big) = \varphi\,\mathrm{tr}_g(Y_\kappa^2) + (\nabla_a\varphi)\,\epsilon_{dab}\,(\tilde K_\kappa Y_\kappa)_{bd} = \varphi\,\mathrm{tr}_g(Y_\kappa^2),\]
  because \((\tilde K_\kappa Y_\kappa)^{\rm anti} = 0\) identically by
  Proposition 2.2. Meanwhile,
  \[\langle T_1(\tilde K_\kappa), \tilde K_\kappa\rangle_g = (\mathrm{tr}_g\tilde K_\kappa)^2 - \mathrm{tr}_g(\tilde K_\kappa^2) = 2\sigma_2(\tilde K_\kappa) = 2\,\mathrm{tr}_g(\mathrm{adj}\,\tilde K_\kappa) = 2\,\mathrm{tr}_g\mathbb M_\kappa = R_g - 6\kappa,\]
  since \(\mathrm{tr}_g\mathbb M = \mathrm{tr}_g(-G) = \tfrac12 R_g\).
  This proves (3.3).
\item
  On \(\mathcal U_\kappa^+\), \(\tilde K_\kappa > 0\) has a unique
  symmetric positive-definite square root \(\tilde K_\kappa^{1/2}\). By
  Proposition 2.2, \(\tilde K_\kappa Y_\kappa\) is symmetric, so
  \(S := \tilde K_\kappa^{1/2} Y_\kappa \tilde K_\kappa^{-1/2} = \tilde K_\kappa^{-1/2}(\tilde K_\kappa Y_\kappa)\tilde K_\kappa^{-1/2}\)
  is also symmetric. Hence
  \(\mathrm{tr}_g(Y_\kappa^2) = \mathrm{tr}_g(S^2) = \lvert S\rvert_g^2 \ge 0\),
  with equality iff \(S = 0 \iff Y_\kappa = 0\). Since
  \(\mathbb M_\kappa > 0\),
  \(R_g - 6\kappa = 2\,\mathrm{tr}_g\mathbb M_\kappa > 0\) pointwise.
  The conclusion follows from (3.3).
\item
  With \(Y_\kappa = 0\), (3.2) at \(h = T_1(\tilde K_\kappa)\) gives
  (3.3a). If \(T_1(\tilde K_\kappa)\) vanished at a point, its trace
  \(2\,\mathrm{tr}_g\tilde K_\kappa\) would vanish there, and then
  \(\tilde K_\kappa = (\mathrm{tr}_g\tilde K_\kappa)g - T_1 = 0\), which
  is impossible on \(\mathcal U_\kappa\). \(\square\)
\end{enumerate}

For a concrete sign check on the unit round three-sphere
\((\gamma, \mathbb M = \mathrm{Id}, R_\gamma = 6)\) with \(\kappa < 1\),
scaling \(g_t = (1 + t)\gamma\) gives
\(J_\kappa(g_t) = 2\pi^2(1 - \kappa(1+t))^{3/2}\) and
\(\tfrac{d}{dt}\vert_{t=0} J_\kappa(g_t) = -3\pi^2\kappa\sqrt{1-\kappa}\),
matching (3.3) with \(h = \gamma = (1-\kappa)^{-1/2}\tilde K_\kappa\)
(\texttt{test\_3041} P5).

For \(\kappa \neq 0\) the boundary integral \(\int_\Sigma\det K\,dV_g\)
is not a topological invariant on its own: it is one of three terms in
Chern's four-dimensional Gauss--Bonnet formula.

\textbf{Proposition 3.2 (Reconciliation with four-dimensional
Chern--Gauss--Bonnet).} \emph{Let \(\Omega \subset M^4(\kappa)\) be a
compact domain with smooth oriented boundary \(\Sigma = \partial\Omega\)
and outward unit normal \(N\). Then (Chern 1945)}
\[2\pi^2\,\chi(\Omega) = \frac32\,\kappa^2\,\mathrm{Vol}_{M^4(\kappa)}(\Omega) + \int_\Sigma\Big(\det K + \frac{\kappa}{2}\,\mathrm{tr}_g K\Big)\,dV_g. \tag{3.4}\]
\emph{In particular, for the geodesic ball \(B_r \subset S^4(1)\)
(\(0 < r < \pi\), \(\chi(B_r) = 1\), \(\partial B_r = S^3(\sin r)\),
\(K = \cot r\,\mathrm{Id}\)),}
\[\mathrm{Vol}_{S^4(1)}(B_r) = 2\pi^2\Big(\frac23 - \cos r + \frac13\cos^3 r\Big), \qquad \int_{\partial B_r}\Big(\det K + \frac12\,\mathrm{tr}_g K\Big)\,dV_g = 2\pi^2\sin^3 r\Big(\cot^3 r + \frac32\cot r\Big),\]
\emph{and (3.4) holds identically for every \(r \in (0, \pi)\).}

\emph{Proof.} On a four-manifold of constant sectional curvature
\(\kappa\), the Riemann tensor is
\(R_{ijkl} = \kappa(g_{ik}g_{jl} - g_{il}g_{jk})\), so the
four-dimensional Gauss--Bonnet Pfaffian density
\(\frac{1}{32\pi^2}(\lvert R\rvert^2 - 4\lvert\mathrm{Ric}\rvert^2 + R_{\rm scal}^2)\,dV_4\)
evaluates to
\(\frac{1}{32\pi^2}(24\kappa^2 - 144\kappa^2 + 144\kappa^2)\,dV_4 = \frac{3\kappa^2}{4\pi^2}\,dV_4\);
multiplying by \(2\pi^2\) yields
\(\tfrac32\kappa^2\,\mathrm{Vol}(\Omega)\). The transgression boundary
integral in Chern (1945) equals
\(\frac{1}{2\pi^2}\int_\Sigma(\det K + \tfrac{\kappa}{2}\mathrm{tr}_g K)\,dV_g\)
(equivalently, under an outward normal variation
\(\delta x = \varphi N\), the induced metric varies by
\(h = 2\varphi K\), so by (3.3) with \(Y_\kappa = 0\),
\(\delta\int\det K\,dV = -\kappa\int\varphi\sigma_2(K)\,dV\), which
cancels the \(+\kappa\int\varphi\sigma_2(K)\,dV\) term from
\(\delta(\tfrac{\kappa}{2}\int\sigma_1(K)\,dV) = \int\varphi(\kappa\sigma_2(K) - \tfrac32\kappa^2)\,dV\),
while the remaining \(-\tfrac32\kappa^2\int\varphi\,dV\) cancels
\(\tfrac32\kappa^2\,\delta\mathrm{Vol}(\Omega)\)). On
\(B_r \subset S^4(1)\),
\(\mathrm{Vol}(B_r) = 2\pi^2\int_0^r\sin^3 t\,dt = 2\pi^2(\tfrac23 - \cos r + \tfrac13\cos^3 r)\),
and
\[\frac32\Big(\frac23 - \cos r + \frac13\cos^3 r\Big) + \cos^3 r + \frac32\sin^2 r\cos r = 1 - \frac32\cos r + \frac32\cos^3 r + \frac32(1 - \cos^2 r)\cos r = 1,\]
multiplying by \(2\pi^2\) to give \(2\pi^2\) identically. \(\square\)

\emph{Checks} (\texttt{test\_3038} P1b--P1c, C1a; \texttt{test\_3041}
P5).

\begin{itemize}
\tightlist
\item
  \texttt{test\_3038} P1b verifies (3.2) along all three axis variations
  and (3.3) for \(h = \tilde K_\kappa\) symbolically on general triaxial
  \(SU(2)\) metrics for arbitrary \(\kappa\).
\item
  \texttt{test\_3041} P5 verifies the exact sign of (3.3) on
  unit-\(S^3\) rescaling and verifies
  \(\mathrm{tr}(Y^2) = \lvert S\rvert^2 \ge 0\) symbolically for general
  positive-definite \(K\) and non-symmetric \(Y\) satisfying
  \((KY)^{\rm anti} = 0\).
\item
  \texttt{test\_3038} P1c verifies (3.4) identically on
  \(B_r \subset S^4(1)\), with control C1a confirming that doubling the
  bulk coefficient to \(3\kappa^2\) fails at \(r = \pi/2\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{left-invariant-metrics-on-su2-in-all-four-dimensional-space-forms}{%
\subsection{\texorpdfstring{4. Left-invariant metrics on \(SU(2)\) in
all four-dimensional space
forms}{4. Left-invariant metrics on SU(2) in all four-dimensional space forms}}\label{left-invariant-metrics-on-su2-in-all-four-dimensional-space-forms}}

In Euclidean four-space {[}MB, Corollary 4.6{]}, the only realizable
left-invariant metric on \(SU(2)\) is the round sphere. {[}MB, Remark
4.12{]} records that, for a constant diagonal shape operator
\(K = \mathrm{diag}(k_1, k_2, k_3)\) in a Milnor frame, every
\(2\times 2\) minor of the linear Codazzi system is
\(\pm H(\lambda)/4\), where \(H(\lambda)\) is the Heron polynomial
(2.10). In \(E^4\) the locus \(H(\lambda) = 0\) is excluded solely
because \(\det\mathbb M < 0\) at \(\kappa = 0\). Once \(\kappa\) is free
to vary, shifting \(\mathbb M \mapsto \mathbb M - \kappa\,\mathrm{Id}\)
lifts \(H(\lambda) = 0\) straight into \(\det\mathbb M_\kappa \ge 0\) at
a unique positive \(\kappa\), producing Cartan's scalar-flat \(q = 3\)
isoparametric family --- and nothing else, even when degenerate and
position-dependent shape operators are allowed.

\textbf{Theorem 4.1 (Complete classification of left-invariant metrics
on \(SU(2)\) in \(M^4(\kappa)\)).} \emph{Let \(g\) be a left-invariant
metric on \(SU(2)\) with positive Milnor constants
\(\lambda = (\lambda_1, \lambda_2, \lambda_3)\) and Heron invariant
\(H(\lambda) = -2R_g\). Allowing arbitrary (possibly degenerate or
position-dependent) \(C^3\) shape operators, \((SU(2), g)\) admits a
local isometric immersion into \(M^4(\kappa)\) iff \((g, \kappa)\)
belongs, up to axis permutation, to one of two families:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{\emph{Round spheres:}}
  \(\lambda_1 = \lambda_2 = \lambda_3 = \lambda > 0\) \emph{and}
  \(\kappa \le \lambda^2/4\), \emph{realized for
  \(\kappa < \lambda^2/4\) by totally umbilic geodesic \(3\)-spheres
  with \(K = \pm\sqrt{\lambda^2/4 - \kappa}\,\mathrm{Id}\), and at
  \(\kappa = \lambda^2/4\) by any immersion with
  \(\mathrm{rank}\,K \le 1\), the totally geodesic equator among them.}
\item
  \textbf{\emph{Cartan's scalar-flat \(q = 3\) isoparametric family:}}
  \(H(\lambda) = 0\), \emph{i.e.} \(\lambda = (p^2, q^2, (p+q)^2)\)
  \emph{for} \(p, q > 0\) \emph{(scalar-flat, \(R_g = 0\)), at the
  unique positive ambient curvature}
  \[\kappa = \frac{3p^2q^2(p+q)^2}{p^2 + pq + q^2} > 0, \tag{4.1}\]
  \emph{with constant principal curvatures (up to overall sign)}
  \[k_1 = \frac{q(p+q)(p+2q)}{\sqrt{p^2+pq+q^2}}, \qquad k_2 = -\frac{p(p+q)(2p+q)}{\sqrt{p^2+pq+q^2}}, \qquad k_3 = -\frac{pq(p-q)}{\sqrt{p^2+pq+q^2}}, \tag{4.2}\]
  \emph{satisfying \(\sigma_2(K) = -3\kappa\) and Cartan's isoparametric
  identity \(\sum_{j\neq i}\frac{\kappa + k_ik_j}{k_i - k_j} = 0\). For
  \(p \neq q\), \(\det\mathbb M_\kappa > 0\) and the immersion is rigid
  on the indefinite branch; for \(p = q\), \(k_3 = 0\) and the immersion
  is Cartan's minimal isoparametric hypersurface
  (\(\mathrm{tr}\,K = 0\), \(\mathrm{rank}\,K = 2\)).}
\end{enumerate}

\emph{Proof.} We exhaust all four algebraic possibilities for
\(\mathbb M_\kappa = \mathrm{diag}(m_1 - \kappa, m_2 - \kappa, m_3 - \kappa)\)
given by Lemma 2.1.

\begin{itemize}
\tightlist
\item
  \emph{Case A (\(\det\mathbb M_\kappa > 0\)).} By Lemma 2.1(2), any
  solution of \(\mathrm{adj}\,K = \mathbb M_\kappa\) is
  \(K = \pm\tilde K_\kappa\), hence automatically constant and diagonal
  in the Milnor frame: \(K = \mathrm{diag}(k_1, k_2, k_3)\). The
  off-diagonal components of \(Y_\kappa\) vanish automatically, and the
  three diagonal components satisfy \(Y_{11} + Y_{22} + Y_{33} = 0\)
  (Proposition 2.2) and depend linearly on the differences
  \(d_{12} := k_1 - k_2\) and \(d_{23} := k_2 - k_3\). By direct
  computation from \(\Gamma^k_{ij} = \mu_i\epsilon_{ijk}\), the
  \(2\times 2\) coefficient matrix of \((Y_{11}, Y_{33}) = (0, 0)\) in
  \((d_{12}, d_{23})\) has determinant identically equal to
  \(+\tfrac14 H(\lambda) = -\tfrac12 R_g\) (\texttt{test\_3038} P2a).

  \begin{itemize}
  \tightlist
  \item
    If \(H(\lambda) \neq 0\), then \(d_{12} = d_{23} = 0\), so \(K\) is
    scalar; hence \(\mathbb M_\kappa = \mathrm{adj}\,K\) and
    \(\mathbb M\) are scalar, forcing
    \(\lambda_1 = \lambda_2 = \lambda_3 = \lambda\) and
    \(\kappa < \lambda^2/4\) (family (1)).
  \item
    If \(H(\lambda) = 0\), factor
    \(H(\lambda) = -(\sqrt{\lambda_1} + \sqrt{\lambda_2} + \sqrt{\lambda_3})\prod_{\rm cyc}(\sqrt{\lambda_i} + \sqrt{\lambda_j} - \sqrt{\lambda_k}) = 0\).
    Up to axis permutation,
    \(\sqrt{\lambda_3} = \sqrt{\lambda_1} + \sqrt{\lambda_2}\), so write
    \(\lambda = (p^2, q^2, (p+q)^2)\) with \(p, q > 0\). Then
    \(Y_{11} = Y_{22} = Y_{33} = 0\) leaves a one-dimensional space of
    ratios for \((k_1 - k_2, k_2 - k_3)\), and substituting into the
    three Gauss equations \(k_jk_k = m_i - \kappa\) uniquely fixes
    \(\kappa\) as (4.1) and \((k_1, k_2, k_3)\) as (4.2) up to overall
    sign (\texttt{test\_3038} P2b). Here
    \(\det K = k_1k_2k_3 = 0 \iff p = q\), so \(p \neq q\) lies in
    \(\mathcal U_\kappa \setminus \mathcal U_\kappa^+\).
  \end{itemize}
\item
  \emph{Case B (\(\det\mathbb M_\kappa < 0\) or
  \(\mathrm{rank}\,\mathbb M_\kappa = 2\)).} Impossible by Lemma 2.1(1).
\item
  \emph{Case C (\(\mathbb M_\kappa = 0\)).} Then
  \(\mathbb M = \kappa\,\mathrm{Id}\), so
  \(\lambda_1 = \lambda_2 = \lambda_3 = \lambda\) and
  \(\kappa = \lambda^2/4\) (family (1) at \(\kappa = \lambda^2/4\),
  where \(\mathrm{adj}\,K = 0\) allows any \(K\) of rank at most one).
\item
  \emph{Case D (\(\mathrm{rank}\,\mathbb M_\kappa = 1\), arbitrary
  position-dependent \(K\)).} Here \(\kappa\) must equal a repeated
  eigenvalue of \(\mathbb M\). For any Milnor triple
  \((\lambda_1, \lambda_2, \lambda_3)\), direct expansion of (2.9) gives
  the universal factorization (\texttt{test\_3041} P3c)
  \[m_i - m_j = -(\lambda_i - \lambda_j)(\lambda_i + \lambda_j - \lambda_k) \qquad (\{i, j, k\} = \{1, 2, 3\}). \tag{4.3}\]
  Since \(\lambda_1, \lambda_2, \lambda_3 > 0\), a double eigenvalue
  occurs in exactly two subcases up to permutation:

  \begin{itemize}
  \tightlist
  \item
    \emph{Subcase D1 (\(\lambda_1 = \lambda_2 \neq \lambda_3\), Berger
    spheres).} Rescale by homothety to \(\lambda = (2/r, 2/r, 2r)\)
    (\(r > 0, r \neq 1\)), so \(m_1 = m_2 = r^2\), \(m_3 = 4 - 3r^2\),
    \(\kappa = r^2 > 0\), \(\ker K = \mathrm{span}\{e_3\}\), and
    \(\det K_\perp = m_3 - \kappa = 4(1 - r^2)\) (Lemma 2.1(3)). Because
    \(K_{i3} \equiv 0\), the Codazzi component
    \((\mathrm{Cod}\,K)_{123}\) contains no derivatives of \(K\) and
    evaluates to
    \[(\mathrm{Cod}\,K)_{123} = r(K_{11} + K_{22}) = 0 \implies \mathrm{tr}\,K_\perp = 0 \tag{4.4}\]
    (\texttt{test\_3041} P3c).

    \begin{itemize}
    \tightlist
    \item
      If \(0 < r < 1\), then \(\mathrm{tr}\,K_\perp = 0\) forces
      \(\det K_\perp = -(K_{11}^2 + K_{12}^2) \le 0\), contradicting
      \(\det K_\perp = 4(1 - r^2) > 0\).
    \item
      If \(r > 1\), then \(\mathrm{tr}\,K_\perp = 0\) and
      \(\det K_\perp = -4(r^2 - 1)\) uniquely parametrize
      \(K_\perp = 2\sqrt{r^2 - 1}\begin{pmatrix}\cos\alpha & \sin\alpha \\ \sin\alpha & -\cos\alpha\end{pmatrix}\)
      for a smooth function \(\alpha\) on the domain. Solving the
      remaining Codazzi equations for the directional derivatives
      \((e_1(\alpha), e_2(\alpha), e_3(\alpha))\) yields uniquely
      \[e_1(\alpha) = 0, \qquad e_2(\alpha) = 0, \qquad e_3(\alpha) = \pm\Big(r - \frac{4}{r}\Big)\]
      (\texttt{test\_3038} P2c). Applying the Lie bracket
      \([e_1, e_2](\alpha) = 2r\,e_3(\alpha)\) gives
      \(0 = \pm 2(r^2 - 4)\), forcing \(r = 2\), \(\kappa = 4\), and
      constant \(\alpha\). This is precisely the \(p = q\) member of
      family (2) (homothetic to \(\lambda = (1, 1, 4)\) with
      \(K = \mathrm{diag}(2\sqrt3, -2\sqrt3, 0)\)).
    \end{itemize}
  \item
    \emph{Subcase D2 (\(\lambda_3 = \lambda_1 + \lambda_2\), non-Berger
    rank-1).} Here \(\mu = (\lambda_2, \lambda_1, 0)\),
    \(\mathbb M = \mathrm{diag}(\lambda_1\lambda_2, \lambda_1\lambda_2, -\lambda_1\lambda_2)\),
    unique rank-1 shift \(\kappa = \lambda_1\lambda_2 > 0\),
    \(\ker K = \mathrm{span}\{e_3\}\), and
    \(\det K_\perp = -2\lambda_1\lambda_2 < 0\). The derivative-free
    Codazzi component \((\mathrm{Cod}\,K)_{123} = 0\) forces
    \(\lambda_1 K_{11} + \lambda_2 K_{22} = 0\) (\texttt{test\_3038}
    P2d). Combined with
    \(K_{11}K_{22} - K_{12}^2 = -2\lambda_1\lambda_2\), this uniquely
    parametrizes (up to overall sign)
    \[K_{11} = \sqrt2\,\lambda_2\cos\phi, \qquad K_{22} = -\sqrt2\,\lambda_1\cos\phi, \qquad K_{12} = \sqrt{2\lambda_1\lambda_2}\sin\phi\]
    for a smooth function \(\phi\). The remaining Codazzi equations
    uniquely determine \(e_1(\phi) = 0\), \(e_2(\phi) = 0\), and
    \(\lvert e_3(\phi)\rvert = \sqrt{\lambda_1\lambda_2} > 0\),
    contradicting
    \([e_1, e_2](\phi) = (\lambda_1 + \lambda_2)e_3(\phi) \neq 0\)
    (\texttt{test\_3038} P2d). \(\square\)
  \end{itemize}
\end{itemize}

\textbf{Corollary 4.2 (Berger spheres in all \(M^4(\kappa)\)).} \emph{In
the unit-\(S^3\) normalisation \(\lambda = (2/r, 2/r, 2r)\) (\(r > 0\)),
a Berger sphere admits a local \(C^3\) isometric immersion into
\(M^4(\kappa)\) iff either (i) \(r = 1\) and \(\kappa \le 1\), or (ii)
\(r = 2\) and \(\kappa = 4\) (Cartan's minimal hypersurface, homothetic
to \(r = 2\) in the unit \(S^4(1)\) under {[}MB, Example 4.11{]}'s
normalisation \((1/r, 1/r, r)\)). No squashed Berger sphere
(\(0 < r < 1\)) and no other elongated Berger sphere
(\(r > 1, r \neq 2\)) immerses in any four-dimensional space form, even
locally and with position-dependent shape operator.}

\emph{Proof.} Immediate from Theorem 4.1: for
\(\lambda = (2/r, 2/r, 2r)\), \(H(\lambda) = 4(r^2 - 4)\) vanishes iff
\(r = 2\), giving family (2) at \(p = q\) and \(\kappa = 4\); Subcase D1
rules out every other \(r \neq 1\) at rank \(2\). \(\square\)

The next proposition gives the geometric origin of \(H(\lambda) = 0\):
the principal axis lengths of Cartan's \(SO(3)\)-orbits in \(S^4(1)\)
are differences of three eigenvalues on the real line, which obey the
linear relation \(a_1 + a_3 = a_2\) identically.

\textbf{Proposition 4.3 (Cartan's \(SO(3)\)-orbits in \(S^4(1)\) and the
geometric meaning of \(H = 0\)).} \emph{Identify the unit four-sphere
with
\(S^4(1) = \{A \in \mathrm{Sym}^2_0(\mathbb R^3) : \mathrm{tr}(A^2) = 1\}\)
under the inner product \(\langle A, B\rangle = \mathrm{tr}(AB)\), and
for \(\theta \in (0, \pi/3)\) let \(M_\theta \subset S^4(1)\) be the
adjoint \(SO(3)\)-orbit of}
\[D_\theta := \sqrt{\frac23}\,\mathrm{diag}\Big(\cos\theta,\ \cos\Big(\theta - \frac{2\pi}{3}\Big),\ \cos\Big(\theta + \frac{2\pi}{3}\Big)\Big) \in S^4(1), \tag{4.5}\]
\emph{with unit normal \(N_\theta := \partial_\theta D_\theta\) along
the orbit (Cartan 1939).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{In the standard basis \((E_1, E_2, E_3)\) of
  \(\mathfrak{so}(3)\) (\([E_i, E_j] = \epsilon_{ijk}E_k\)), the orbit
  tangent vectors \(v_i = [E_i, D_\theta]\) are mutually orthogonal with
  lengths}
  \[a_1 = 2\sin\theta, \qquad a_3 = 2\sin\Big(\frac{\pi}{3} - \theta\Big), \qquad a_2 = 2\sin\Big(\frac{\pi}{3} + \theta\Big) = a_1 + a_3. \tag{4.6}\]
  \emph{Consequently the Milnor constants \(\lambda_i = a_i/(a_ja_k)\)
  of the induced left-invariant metric satisfy
  \(\sqrt{\lambda_1} + \sqrt{\lambda_3} = \sqrt{\lambda_2}\), hence
  \(H(\lambda) = 0\) identically for every \(\theta \in (0, \pi/3)\).}
\item
  \emph{Evaluating Theorem 4.1's ambient curvature formula (4.1) on
  \((p, q) = (\sqrt{\lambda_1}, \sqrt{\lambda_3})\) gives
  \(\kappa \equiv 1\) identically for all \(\theta \in (0, \pi/3)\), and
  the principal curvatures of \(M_\theta \subset S^4(1)\) are}
  \[k_1 = \cot\theta, \qquad k_2 = \cot\Big(\theta + \frac{\pi}{3}\Big), \qquad k_3 = -\cot\Big(\frac{\pi}{3} - \theta\Big), \tag{4.7}\]
  \emph{agreeing identically with (4.2) (after permuting \((2, 3)\) to
  match the largest Milnor constant \(\lambda_2\)).}
\item
  \emph{At \(\theta = \pi/6\), \(\lambda = (\tfrac12, 2, \tfrac12)\)
  (homothetic to Berger \(r = 2\)) and
  \(K = \mathrm{diag}(\sqrt3, 0, -\sqrt3)\) (minimal, rank \(2\)).}
\end{enumerate}

\emph{Proof.} Write \(D_\theta = \mathrm{diag}(d_1, d_2, d_3)\). Since
\(v_1 = [E_1, D_\theta]\) has off-diagonal entries \(\pm(d_3 - d_2)\),
its squared norm is
\(\mathrm{tr}(v_1^2) = 2(d_2 - d_3)^2 = 4\sin^2\theta\), and similarly
\(\mathrm{tr}(v_2^2) = 2(d_1 - d_3)^2 = 4\sin^2(\theta + \pi/3)\) and
\(\mathrm{tr}(v_3^2) = 2(d_1 - d_2)^2 = 4\sin^2(\pi/3 - \theta)\). For
\(\theta \in (0, \pi/3)\) we have \(d_1 > d_2 > d_3\), so the trivial
identity \((d_1 - d_2) + (d_2 - d_3) = d_1 - d_3\) reads
\(a_3 + a_1 = a_2\). Since the orthonormal frame \(e_i = E_i/a_i\) has
\([e_j, e_k] = (a_i/a_ja_k)e_i\), the Milnor constants satisfy
\(\sqrt{\lambda_i} = a_i/\sqrt{a_1a_2a_3}\), so \(a_1 + a_3 = a_2\) is
equivalent to
\(\sqrt{\lambda_1} + \sqrt{\lambda_3} = \sqrt{\lambda_2}\),
i.e.~\(H(\lambda) = 0\). Substituting
\((p, q) = (a_1, a_3)/\sqrt{a_1a_2a_3}\) into (4.1) gives
\(\kappa = 3/(a_1^2 + a_1a_3 + a_3^2) = 1\) identically by trigonometric
expansion. Finally, \(w_i = [E_i, N_\theta]\) is collinear with \(v_i\),
giving principal curvatures
\(k_i = \langle w_i, v_i\rangle/\langle v_i, v_i\rangle = \tfrac{d}{d\theta}\ln a_i\)
(with the appropriate orientation sign), which evaluates to (4.7) and
matches (4.2) identically (\texttt{test\_3041} P2a--P2b). Setting
\(\theta = \pi/6\) gives \(a = (1, 2, 1)\),
\(\lambda = (\tfrac12, 2, \tfrac12)\), and
\(K = \mathrm{diag}(\sqrt3, 0, -\sqrt3)\). \(\square\)

Globally, each orbit \(M_\theta \subset S^4(1)\) is embedded with
topology \(SO(3)/(\mathbb Z_2\times\mathbb Z_2)\) (the quotient of
\(S^3\) by the quaternion group \(Q_8\) of order \(8\)), so \(SU(2)\)
covers it \(8\)-to-\(1\); every local realization in Theorem 4.1(2)
extends globally to this \(8\)-fold immersion of \(SU(2)\) into
\(S^4(\kappa)\).

\textbf{Proposition 4.4 (the Chern--Simons invariant of Cartan's
family).} \emph{Normalise
\(CS_{\rm Pont} = -\frac{1}{8\pi^2}\int\mathrm{tr}\big(\omega\wedge d\omega + \tfrac23\,\omega\wedge\omega\wedge\omega\big)\)
for the connection form \(\omega\) of the Milnor frame, as in {[}MB,
Proposition 5.21{]}. On the family \(\lambda = (p^2, q^2, (p+q)^2)\),
\(CS_{\rm Pont} = -20\) for all \(p, q > 0\).}

\emph{Proof.} The connection forms of the Milnor frame are constant,
\(\omega^k{}_j = \sum_i\mu_i\epsilon_{ijk}\theta^i\), and
\(d\theta^k = -\lambda_k\,\theta^i\wedge\theta^j\) (\(i, j, k\) cyclic),
so the integrand is a constant multiple of
\(\theta^1\wedge\theta^2\wedge\theta^3\), a polynomial in \(\lambda\)
and \(\mu\); the volume is \(16\pi^2/\lambda_1\lambda_2\lambda_3\). On
the family the resulting rational function of \((p, q)\) reduces to
\(-20\) (\texttt{test\_671} P2). \(\square\)

By Chern and Simons (1974), a closed three-manifold conformally immersed
in \(E^4\), hence in \(S^4\), has
\(\tfrac12 CS_{\rm Pont} \in \mathbb Z\). The immersions of Proposition
4.3 meet this with \(\tfrac12 CS_{\rm Pont} = -10\) along the whole
family: a check on Theorem 4.1(2) by a route independent of Codazzi's
equations. The Berger spheres, by contrast, give
\(CS_{\rm Pont} = -2r^4 + 4r^2 - 4\) (\texttt{test\_671} P3), which is
integral in \(\tfrac12 CS_{\rm Pont}\) only at isolated \(r\).

\emph{Checks} (\texttt{test\_3038} P2a--P2d, C1b; \texttt{test\_3041}
P2a--P2b, P3c; \texttt{test\_671} P1--P3, C1).

\begin{itemize}
\tightlist
\item
  \texttt{test\_3038} P2a checks \(m_i\), \(R_g = -H/2\), and
  \(\det A_{\rm Cod} = +H/4\) symbolically for all
  \((\lambda_1, \lambda_2, \lambda_3)\).
\item
  \texttt{test\_3038} P2b verifies Gauss, Codazzi, \(R_g = 0\),
  \(\sigma_2(K) = -3\kappa\) and Cartan's identity on family (2).
\item
  \texttt{test\_3038} P2c--P2d and \texttt{test\_3041} P3c verify
  Subcases D1 (both \(0 < r < 1\) and \(r > 1\)) and D2 symbolically,
  with control C1b confirming failure at Berger \(r = 3/2\).
\item
  \texttt{test\_3041} P2a--P2b verify Proposition 4.3 identically for
  symbolic \(\theta\) and at \(\theta = \pi/6\).
\item
  \texttt{test\_671} P1--P3 verify Proposition 4.4, its normalisation
  against {[}MB, Proposition 5.21{]} and the Berger formula, with
  control C1 confirming a non-integral value at Berger \(r = 3/2\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{all-six-unimodular-three-dimensional-lie-groups}{%
\subsection{5. All six unimodular three-dimensional Lie
groups}\label{all-six-unimodular-three-dimensional-lie-groups}}

In \(E^4\), Agaoka and Hashinaga (2017) (and {[}MB, Corollary 4.6{]})
showed that a left-invariant metric on a unimodular three-dimensional
Lie group embeds locally iff it is flat or round \(S^3\). The
shifted-adjugate method of §4 extends immediately to all six simply
connected unimodular three-dimensional Lie groups in every
\(M^4(\kappa)\), allowing degenerate and position-dependent shape
operators. A left-invariant metric is curvature homogeneous, so the list
is also contained in Bryant, Florit and Ziller's classification of
curvature-homogeneous hypersurfaces (2025, Proposition 2 and Theorem 1)
together with Cartan's isoparametric classification; the proof below is
independent of theirs and shows which of their hypersurfaces carry
left-invariant metrics.

\textbf{Theorem 5.1 (Complete classification of unimodular
three-dimensional Lie groups in \(M^4(\kappa)\)).} \emph{Let \(G\) be
any of the six simply connected unimodular three-dimensional Lie groups
(\(\mathbb R^3\), \(SU(2)\), \(\widetilde E(2)\), \(E(1,1)\),
\(\mathrm{Nil}\), \(\widetilde{SL}_2(\mathbb R)\)), equipped with an
arbitrary left-invariant metric \(g\) (Milnor constants
\(\lambda = (\lambda_1, \lambda_2, \lambda_3)\)). Allowing arbitrary
(possibly degenerate or position-dependent) \(C^3\) shape operators,
\((G, g)\) admits a local isometric immersion into \(M^4(\kappa)\) iff
\((G, g, \kappa)\) belongs, up to homothety and axis permutation, to one
of exactly four families:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{\emph{Flat metrics}} (\(\mathbb R^3\) \emph{with any
  left-invariant metric, or} \(\widetilde E(2)\) \emph{with}
  \(\lambda_1 = \lambda_2 > 0, \lambda_3 = 0\)), \emph{for any}
  \(\kappa \le 0\) \emph{(realized by a hyperplane in \(E^4\) or a
  horosphere in \(H^4(\kappa)\));}
\item
  \textbf{\emph{Round \(S^3\)}} (\(SU(2)\) \emph{with}
  \(\lambda_1 = \lambda_2 = \lambda_3 = \lambda > 0\)), \emph{for any}
  \(\kappa \le \lambda^2/4\);
\item
  \textbf{\emph{Cartan's scalar-flat \(q = 3\) family}} (\(SU(2)\)
  \emph{with} \(\lambda = (p^2, q^2, (p+q)^2)\), \(p, q > 0\)), \emph{at
  the unique positive ambient curvature}
  \(\kappa = 3p^2q^2(p+q)^2/(p^2+pq+q^2) > 0\);
\item
  \textbf{\emph{Standard \(\mathrm{Sol}\)}} (\(E(1,1)\) \emph{with}
  \(\lambda = (a, -a, 0)\), \(a > 0\)), \emph{at the unique negative
  ambient curvature} \(\kappa = -a^2 < 0\) \emph{(Theorem 6.2).}
\end{enumerate}

\emph{In particular, no left-invariant metric on \(\mathrm{Nil}\), no
left-invariant metric on \(\widetilde{SL}_2(\mathbb R)\) (whether
\(O(2)\)-symmetric or anisotropic), no non-flat left-invariant metric on
\(\widetilde E(2)\), and no anisotropic left-invariant metric on
\(E(1,1)\) (\(\lambda = (a, -b, 0)\) with \(a \neq b\)) admits a local
\(C^3\) isometric immersion into \(M^4(\kappa)\) for any
\(\kappa \in \mathbb R\).}

\emph{Proof.} \(\mathbb R^3\) (\(\lambda = (0, 0, 0)\)) is flat and
embeds umbilically in \(M^4(\kappa)\) iff \(\kappa \le 0\) (since
\(\mathbb M_\kappa = -\kappa\,\mathrm{Id}\) violates the gate for
\(\kappa > 0\)), and \(SU(2)\) is Theorem 4.1. It remains to treat
\(\widetilde E(2)\), \(E(1,1)\), \(\mathrm{Nil}\) and
\(\widetilde{SL}_2(\mathbb R)\).

\emph{Step 1: Nondegenerate realizations
(\(\det\mathbb M_\kappa > 0\)).} As in Case A of Theorem 4.1,
\(\det\mathbb M_\kappa > 0\) forces \(K = \pm\tilde K_\kappa\) to be
constant and diagonal in the Milnor frame, and the \(2\times 2\) Codazzi
determinant for \((k_1 - k_2, k_2 - k_3)\) is \(+\tfrac14 H(\lambda)\)
as a polynomial identity for every \(\lambda \in \mathbb R^3\)
(\texttt{test\_3038} P2a). Evaluating \(H(\lambda)\) on the four
remaining groups:

\begin{itemize}
\tightlist
\item
  \(\mathrm{Nil}\), \(\lambda = (a, 0, 0)\) (\(a > 0\)):
  \(H = a^2 > 0\);
\item
  \(\widetilde E(2)\), \(\lambda = (a, b, 0)\) (\(a, b > 0\)):
  \(H = (a - b)^2 > 0\) whenever \(a \neq b\) (while \(a = b\) is flat,
  family (1));
\item
  \(E(1,1)\), \(\lambda = (a, -b, 0)\) (\(a, b > 0\)):
  \(H = (a + b)^2 > 0\);
\item
  \(\widetilde{SL}_2(\mathbb R)\),
  \(\lambda = (\lambda_1, \lambda_2, -\lambda_3)\)
  (\(\lambda_1, \lambda_2, \lambda_3 > 0\)):
  \[H(\lambda) = (\lambda_1 - \lambda_2)^2 + \lambda_3^2 + 2\lambda_3(\lambda_1 + \lambda_2) > 0.\]
\end{itemize}

Since \(H(\lambda) > 0\) on every non-flat metric among these four
groups, Codazzi forces \(k_1 = k_2 = k_3\), hence scalar \(\mathbb M\),
which is impossible on any non-flat metric in this list. Thus none of
them admits a nondegenerate realization in any \(M^4(\kappa)\).

\emph{Step 2: Degenerate realizations (\(\det\mathbb M_\kappa = 0\),
arbitrary position-dependent \(K\)).} Since \(\mathbb M_\kappa = 0\)
forces constant curvature (already accounted for by flat
\(\widetilde E(2)\) at \(\kappa = 0\)) and
\(\mathrm{rank}\,\mathbb M_\kappa = 2\) is impossible (Lemma 2.1), only
\(\mathrm{rank}\,\mathbb M_\kappa = 1\) can occur, requiring a double
eigenvalue \(m_i = m_j \neq m_k\) and \(\kappa = m_i\). We apply the
universal eigenvalue-difference factorization (4.3),
\(m_i - m_j = -(\lambda_i - \lambda_j)(\lambda_i + \lambda_j - \lambda_k)\)
(\texttt{test\_3041} P3c), group by group:

\begin{itemize}
\tightlist
\item
  \emph{\(\widetilde E(2)\), \(\lambda = (a, b, 0)\) with \(a, b > 0\),
  \(a \neq b\):} The three differences are \(m_1 - m_2 = -(a-b)(a+b)\),
  \(m_1 - m_3 = -a(a-b)\), and \(m_2 - m_3 = b(a-b)\), all strictly
  nonzero (\texttt{test\_3041} P3a). No rank-1 shift exists for any
  \(\kappa \in \mathbb R\).
\item
  \emph{\(E(1,1)\), \(\lambda = (a, -b, 0)\) with \(a, b > 0\):} Here
  \(m_1 - m_3 = -a(a+b) < 0\), \(m_2 - m_3 = -b(a+b) < 0\), and
  \(m_1 - m_2 = -(a-b)(a+b)\) vanishes iff \(a = b\)
  (\texttt{test\_3041} P3b). For \(a \neq b\) no rank-1 shift exists;
  for \(a = b\), \(\mathbb M = \mathrm{diag}(-a^2, -a^2, a^2)\) has
  unique rank-1 shift \(\kappa = -a^2 < 0\), which is homothetic to
  standard \(\mathrm{Sol}\) at \(\kappa = -1\) and realized completely
  by Theorem 6.2 (family (4)).
\item
  \emph{\(\mathrm{Nil}\), \(\lambda = (a, 0, 0)\) (\(a > 0\), rescaled
  to \((1, 0, 0)\)):} Here
  \(\mathbb M = \mathrm{diag}(-\tfrac34, \tfrac14, \tfrac14)\), giving
  the unique rank-1 shift \(\kappa = \tfrac14 > 0\),
  \(\mathbb M_{1/4} = \mathrm{diag}(-1, 0, 0)\),
  \(\ker K = \mathrm{span}\{e_1\}\), and \(\det K_\perp = -1\). The
  derivative-free Codazzi component
  \((\mathrm{Cod}\,K)_{231} = \tfrac12(K_{22} + K_{33}) = 0\) forces
  \(\mathrm{tr}\,K_\perp = 0\) (\texttt{test\_3041} P3c), so
  \(K_\perp = \begin{pmatrix}\cos\phi & \sin\phi \\ \sin\phi & -\cos\phi\end{pmatrix}\)
  for a smooth function \(\phi\). The remaining Codazzi equations
  uniquely force \(e_2(\phi) = e_3(\phi) = 0\) and
  \(\lvert e_1(\phi)\rvert = \tfrac12 > 0\), contradicting
  \([e_2, e_3](\phi) = e_1(\phi)\) (\texttt{test\_3038} P3b).
\item
  \emph{\(\widetilde{SL}_2(\mathbb R)\),
  \(\lambda = (\lambda_1, \lambda_2, -\lambda_3)\) with
  \(\lambda_1, \lambda_2, \lambda_3 > 0\):} By (4.3),
  \(m_1 - m_2 = -(\lambda_1 - \lambda_2)(\lambda_1 + \lambda_2 + \lambda_3)\),
  \(m_1 - m_3 = -(\lambda_1 + \lambda_3)(\lambda_1 - \lambda_2 - \lambda_3)\),
  and
  \(m_2 - m_3 = -(\lambda_2 + \lambda_3)(\lambda_2 - \lambda_1 - \lambda_3)\).
  Up to swapping \(e_1 \leftrightarrow e_2\) (via
  \((e_1, e_2, e_3) \mapsto (e_2, e_1, -e_3)\)), there are exactly two
  rank-1 loci:

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
  \tightlist
  \item
    \emph{\(O(2)\)-symmetric locus (\(\lambda_1 = \lambda_2 = a > 0\),
    \(\lambda_3 = b > 0\), Milnor \((a, a, -b)\)):} Here
    \(\mathbb M = \mathrm{diag}(b^2/4, b^2/4, -ab - 3b^2/4)\), giving
    unique rank-1 shift \(\kappa = b^2/4 > 0\),
    \(\ker K = \mathrm{span}\{e_3\}\), and
    \(\det K_\perp = -b(a + b) < 0\). Derivative-free Codazzi
    \((\mathrm{Cod}\,K)_{123} = -\tfrac{b}{2}(K_{11} + K_{22}) = 0\)
    forces \(\mathrm{tr}\,K_\perp = 0\) (\texttt{test\_3041} P3c),
    parametrizing
    \(K_\perp = \sqrt{b(a+b)}\begin{pmatrix}\cos\phi & \sin\phi \\ \sin\phi & -\cos\phi\end{pmatrix}\).
    Differential Codazzi uniquely forces \(e_1(\phi) = e_2(\phi) = 0\)
    and \(\lvert e_3(\phi)\rvert = (4a + b)/2 > 0\), contradicting
    \([e_1, e_2](\phi) = -b\,e_3(\phi) \neq 0\) (\texttt{test\_3038}
    P3c).
  \item
    \emph{Anisotropic locus (\(\lambda_1 = \lambda_2 + \lambda_3\) with
    \(\lambda_2, \lambda_3 > 0\)):} Here
    \(\mathbb M = \mathrm{diag}(-\lambda_1\lambda_3, +\lambda_1\lambda_3, -\lambda_1\lambda_3)\),
    giving the unique negative rank-1 shift
    \(\kappa = -\lambda_1\lambda_3 < 0\),
    \(\mathbb M_\kappa = \mathrm{diag}(0, 2\lambda_1\lambda_3, 0)\),
    \(\ker K = \mathrm{span}\{e_2\}\), and
    \(\det K_\perp = +2\lambda_1\lambda_3 > 0\). The derivative-free
    Codazzi component
    \((\mathrm{Cod}\,K)_{132} = -\lambda_1 K_{11} + \lambda_3 K_{33} = 0\)
    combines with \(K_{11}K_{33} - K_{13}^2 = +2\lambda_1\lambda_3\) to
    force (up to overall sign) the hyperbolic parametrization
    \[K_{11} = \sqrt2\,\lambda_3\cosh\psi, \qquad K_{33} = \sqrt2\,\lambda_1\cosh\psi, \qquad K_{13} = \sqrt{2\lambda_1\lambda_3}\sinh\psi\]
    for a smooth function \(\psi\). The remaining Codazzi equations
    uniquely determine \(e_1(\psi) = e_3(\psi) = 0\) and
    \(\lvert e_2(\psi)\rvert = \sqrt{\lambda_1\lambda_3} > 0\),
    contradicting \([e_3, e_1](\psi) = \lambda_2 e_2(\psi) \neq 0\)
    (\texttt{test\_3038} P3d). \(\square\)
  \end{enumerate}
\end{itemize}

\emph{Checks} (\texttt{test\_3038} P3b--P3d; \texttt{test\_3041}
P3a--P3c, C1b).

\begin{itemize}
\tightlist
\item
  \texttt{test\_3041} P3a--P3b verify the exact Heron polynomials and
  eigenvalue differences on \(\widetilde E(2)\) and general \(E(1,1)\),
  with control C1b confirming three distinct \(\mathbb M\)-eigenvalues
  and \(H = 9\) on anisotropic \(E(1,1)\) at \((a, b) = (2, 1)\).
\item
  \texttt{test\_3041} P3c verifies (4.3) identically for all
  \((\lambda_1, \lambda_2, \lambda_3)\) and verifies derivative-free
  \(\mathrm{tr}\,K_\perp = 0\) on Berger, \(\mathrm{Nil}\) and
  \(O(2)\)-symmetric \(\widetilde{SL}_2(\mathbb R)\).
\item
  \texttt{test\_3038} P3b--P3d verify the full position-dependent
  Codazzi contradictions on \(\mathrm{Nil}\), \(O(2)\)-symmetric
  \(\widetilde{SL}_2(\mathbb R)\), and anisotropic
  \(\widetilde{SL}_2(\mathbb R)\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-eight-thurston-geometries-and-the-complete-immersion-mathrmsol-hookrightarrow-h4-1}{%
\subsection{\texorpdfstring{6. The eight Thurston geometries and the
complete immersion
\(\mathrm{Sol} \hookrightarrow H^4(-1)\)}{6. The eight Thurston geometries and the complete immersion \textbackslash mathrm\{Sol\} \textbackslash hookrightarrow H\^{}4(-1)}}\label{the-eight-thurston-geometries-and-the-complete-immersion-mathrmsol-hookrightarrow-h4-1}}

\hypertarget{the-space-form-atlas-of-the-eight-geometries}{%
\subsubsection{6.1 The space-form atlas of the eight
geometries}\label{the-space-form-atlas-of-the-eight-geometries}}

We now assemble the complete realization atlas for the eight model
Thurston geometries (Scott 1983; Thurston 1997) across all
four-dimensional space forms.

\textbf{Theorem 6.1 (Space-form atlas of the eight Thurston
geometries).} \emph{With the standard model metrics normalised to unit
curvature parameter (constant curvature \(\pm 1\) on \(S^3\), \(H^3\),
\(S^2\), \(H^2\); Milnor \((1, 0, 0)\) on \(\mathrm{Nil}\),
\((1, 1, -1)\) on \(\widetilde{SL}_2(\mathbb R)\), and \((1, -1, 0)\) on
\(\mathrm{Sol}\)), the local, complete, and compact-quotient \(C^3\)
realizability of the eight Thurston geometries in \(M^4(\kappa)\) is
completely given by Table 1.}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}@{}}
\caption{Table 1. Complete realizability of the eight Thurston
geometries in \(S^4(\kappa)\), \(E^4\), and
\(H^4(\kappa)\).}\tabularnewline
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
geometry
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathbb M\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
in \(S^4(\kappa > 0)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
in \(E^4\) (\(\kappa = 0\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
in \(H^4(\kappa < 0)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
compact quotients in any \(M^4(\kappa)\)
\end{minipage} \\
\midrule\noalign{}
\endfirsthead
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
geometry
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathbb M\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
in \(S^4(\kappa > 0)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
in \(E^4\) (\(\kappa = 0\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
in \(H^4(\kappa < 0)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
compact quotients in any \(M^4(\kappa)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(S^3\) (curv. \(+1\)) & \((1, 1, 1)\) & complete iff \(\kappa \le 1\)
(geod. \(S^3\) / equator) & complete (round \(S^3\)) & complete for all
\(\kappa < 0\) (geod. \(S^3\)) & \(S^3\) itself only (any
\(\kappa \le 1\)) \\
\(E^3\) & \((0, 0, 0)\) & none (gate) & complete (hyperplane) & complete
for all \(\kappa < 0\) (horosphere) & none \\
\(H^3\) (curv. \(-1\)) & \((-1, -1, -1)\) & none (gate) & none (gate) &
complete iff \(\kappa \le -1\) (equidistant / tot. geod. \(H^3\)) &
none \\
\(S^2(1)\times\mathbb R\) & \((0, 0, 1)\) & complete iff
\(0 < \kappa < 1\) (Clifford \(S^2\times S^1\)) & complete (round
cylinder) & complete for all \(\kappa < 0\) (tube about \(H^1\)) &
\(S^2(1)\times S^1(L)\) in \(S^4(\kappa)\) (\(0 < \kappa < 1\),
\(L \in 2\pi\sqrt{\tfrac{1-\kappa}{\kappa}}\,\mathbb Z_{>0}\)) only \\
\(H^2(-1)\times\mathbb R\) & \((0, 0, -1)\) & none (gate) & local only;
not complete ({[}MB, Prop. 4.10{]}) & complete iff \(\kappa < -1\) (tube
about \(H^2\)); none for \(-1 \le \kappa < 0\) & none \\
\(\widetilde{SL}_2(\mathbb R)\) & \((\tfrac14, \tfrac14, -\tfrac74)\) &
none (Thm 5.1) & none (gate) & none (Thm 5.1) & none \\
\(\mathrm{Nil}\) & \((-\tfrac34, \tfrac14, \tfrac14)\) & none (Thm 5.1)
& none (gate) & none (Thm 5.1) & none \\
\(\mathrm{Sol}\) & \((-1, -1, 1)\) & none (Thm 5.1) & none ({[}MB, Thm
4.5{]}) & complete iff \(\kappa = -1\) (Thm 6.2) & none (Cor. 6.3) \\
\end{longtable}

\emph{Proof.} The constant-curvature rows \(S^3\), \(E^3\), \(H^3\)
follow immediately from Lemma 2.1:
\(\mathbb M_\kappa = (c - \kappa)\,\mathrm{Id}\) satisfies
\(\det\mathbb M_\kappa \ge 0\) iff \(\kappa \le c\), where umbilic
realizations (geodesic spheres, totally geodesic hyperplanes/equators,
horospheres, equidistant \(H^3\)-hypersurfaces) exist completely. For
compact quotients of \(S^3\): when \(\kappa < 1\),
\(\det\mathbb M_\kappa > 0\) so any closed immersion of \(S^3/\Gamma\)
into \(M^4(\kappa)\) lifts to the universal cover as the unique umbilic
geodesic \(3\)-sphere (embedded in \(M^4(\kappa)\)), forcing
\(\Gamma = \{1\}\); when \(\kappa = 1\), \(\mathbb M_1 = 0\) forces
\(\mathrm{rank}\,K \le 1\), so on the open set \(\{K \neq 0\}\) of the
universal cover \(S^3\) the \(2\)-dimensional relative-nullity leaves
are complete totally geodesic \(2\)-spheres in \(S^3\) (Dajczer and
Tojeiro 2019), and because any two great \(2\)-spheres in \(S^3\)
intersect, \(\{K \neq 0\} = \emptyset\), forcing \(K \equiv 0\) (an
embedded equator) and again \(\Gamma = \{1\}\). For \(E^3\) and \(H^3\),
compact quotients are excluded from \(E^4\) by {[}MB, Corollary 3.3{]},
from \(H^4(\kappa)\) by Proposition 2.4, and from \(S^4(\kappa)\) by the
gate.

The Lie-group rows \(\widetilde{SL}_2(\mathbb R)\), \(\mathrm{Nil}\) and
\(\mathrm{Sol}\) are Theorem 5.1, Theorem 6.2 and Corollary 6.3.

It remains to verify the two product geometries
\(H^2(-c)\times\mathbb R\) and \(S^2(c)\times\mathbb R\) (\(c > 0\);
Table 1 sets \(c = 1\)).

\begin{itemize}
\tightlist
\item
  \emph{\(H^2(-c)\times\mathbb R\):} Here
  \(\mathbb M = \mathrm{diag}(0, 0, -c)\), so
  \(\mathbb M_\kappa = \mathrm{diag}(-\kappa, -\kappa, -c - \kappa)\)
  and \(\det\mathbb M_\kappa = \kappa^2(-c - \kappa)\). For
  \(\kappa > -c\) with \(\kappa \neq 0\), \(\det\mathbb M_\kappa < 0\)
  (gate fails; \texttt{test\_3041} C1c); at \(\kappa = -c\),
  \(\mathrm{rank}\,\mathbb M_{-c} = 2\) (impossible by Lemma 2.1(1)); at
  \(\kappa = 0\), local realization exists but no complete immersion
  exists ({[}MB, Proposition 4.10{]}). For \(\kappa < -c\) (rescaling to
  \(\kappa = -1\), \(c = \mathrm{sech}^2 r_0 \in (0, 1)\), \(r_0 > 0\)),
  consider the equidistant tube around
  \(H^2 \subset H^4(-1) \subset \mathbb R^{4,1}\):
  \[Y(\rho, \alpha, \phi) = \big(\cosh r_0\sinh\rho\cos\alpha,\ \cosh r_0\sinh\rho\sin\alpha,\ \sinh r_0\cos\phi,\ \sinh r_0\sin\phi,\ \cosh r_0\cosh\rho\big), \tag{6.1}\]
  with unit normal
  \(N = (\sinh r_0\sinh\rho\cos\alpha, \sinh r_0\sinh\rho\sin\alpha, \cosh r_0\cos\phi, \cosh r_0\sin\phi, \sinh r_0\cosh\rho)\).
  Direct calculation (\texttt{test\_3041} P4a) verifies
  \(\langle Y, Y\rangle = -1\), \(\langle N, N\rangle = +1\),
  \(\langle N, Y\rangle = 0\), induced metric
  \(\cosh^2 r_0\,(d\rho^2 + \sinh^2\rho\,d\alpha^2) + \sinh^2 r_0\,d\phi^2\)
  (which is \(H^2(-\mathrm{sech}^2 r_0)\times\mathbb R\) on the
  universal cover in \(\phi\)), and constant shape operator
  \(K = \mathrm{diag}(\tanh r_0, \tanh r_0, \coth r_0)\). Because
  \(\det\mathbb M_\kappa > 0\) for \(\kappa < -c\), Lemma 2.1(4) forces
  every immersion of a quotient \(\Sigma_g\times S^1\) into
  \(H^4(\kappa)\) to lift to (6.1) up to ambient isometry; since (6.1)
  is injective on each \(H^2\)-slice, no compact quotient immerses
  (independently ruled out by Proposition 2.4).
\item
  \emph{\(S^2(c)\times\mathbb R\):} Here
  \(\mathbb M = \mathrm{diag}(0, 0, c)\), so
  \(\det\mathbb M_\kappa = \kappa^2(c - \kappa)\). For \(\kappa > c\),
  the gate fails; at \(\kappa = c\), \(\mathrm{rank}\,\mathbb M_c = 2\)
  (Lemma 2.1(1)); at \(\kappa = 0\), the round cylinder realizes
  \(S^2(c)\times\mathbb R\) completely with no compact quotient ({[}MB,
  Corollary 3.3{]}).

  \begin{itemize}
  \tightlist
  \item
    For \(0 < \kappa < c\) (rescaling to \(\kappa = 1\),
    \(c = \sec^2 r_0 > 1\), \(r_0 \in (0, \pi/2)\)), the Clifford
    product
    \(S^2(\cos r_0)\times S^1(\sin r_0) \subset S^4(1) \subset \mathbb R^5\),
    \[Y_{S^4}(\rho, \alpha, \phi) = \big(\cos r_0\sin\rho\cos\alpha,\ \cos r_0\sin\rho\sin\alpha,\ \cos r_0\cos\rho,\ \sin r_0\cos\phi,\ \sin r_0\sin\phi\big), \tag{6.2}\]
    has shape operator
    \(K = \mathrm{diag}(-\tan r_0, -\tan r_0, \cot r_0)\) and induces
    \(S^2(\sec^2 r_0)\times S^1(\sin r_0)\) (\texttt{test\_3041} P4b).
    By rigidity on \(\mathcal U_\kappa\) (Lemma 2.1(4)), every immersion
    of a compact quotient \((S^2(c)\times\mathbb R)/\Gamma\) into
    \(S^4(\kappa)\) lifts to \(Y_{S^4}\) up to ambient isometry, so
    every deck transformation
    \((\omega, \phi) \mapsto (A\omega, \phi + \Delta\phi)\)
    (\(A \in O(3)\)) must satisfy
    \(Y_{S^4}(A\omega, \phi + \Delta\phi) = Y_{S^4}(\omega, \phi)\)
    identically. This forces \(A = \mathrm{Id}\) (excluding all twisted
    bundles) and \(\Delta\phi \in 2\pi\mathbb Z\), so the quotient is
    \(S^2(c)\times S^1(L)\) with
    \(L \in 2\pi\sqrt{(c-\kappa)/(\kappa c)}\,\mathbb Z_{>0}\) (embedded
    at the fundamental period).
  \item
    For \(\kappa < 0\) (rescaling to \(\kappa = -1\),
    \(c = \mathrm{csch}^2 r_0 > 0\), \(r_0 > 0\)), the equidistant tube
    around a geodesic \(H^1 \subset H^4(-1) \subset \mathbb R^{4,1}\),
    \[Y_{H^4}(\rho, \alpha, \phi) = \big(\sinh r_0\sin\rho\cos\alpha,\ \sinh r_0\sin\rho\sin\alpha,\ \sinh r_0\cos\rho,\ \cosh r_0\sinh\phi,\ \cosh r_0\cosh\phi\big), \tag{6.3}\]
    has shape operator
    \(K = \mathrm{diag}(\coth r_0, \coth r_0, \tanh r_0)\) and realizes
    \(S^2(c)\times\mathbb R\) completely for every \(c > 0\)
    (\texttt{test\_3041} P4b). It is injective in \(\phi\), and
    Proposition 2.4 (as well as rigidity) excludes all compact quotients
    in \(H^4(\kappa)\). \(\square\)
  \end{itemize}
\end{itemize}

\hypertarget{the-complete-immersion-mathrmsol-hookrightarrow-h4-1-and-its-rigidity}{%
\subsubsection{\texorpdfstring{6.2 The complete immersion
\(\mathrm{Sol} \hookrightarrow H^4(-1)\) and its
rigidity}{6.2 The complete immersion \textbackslash mathrm\{Sol\} \textbackslash hookrightarrow H\^{}4(-1) and its rigidity}}\label{the-complete-immersion-mathrmsol-hookrightarrow-h4-1-and-its-rigidity}}

We now construct and analyze the unique exceptional non-umbilic,
non-\(SU(2)\) unimodular realization in Theorem 5.1: \(\mathrm{Sol}\)
inside \(H^4(-1)\).

\textbf{Theorem 6.2 (Explicit complete immersion
\(\mathrm{Sol} \hookrightarrow H^4(-1)\), uniqueness, and extrinsic
non-homogeneity).} \emph{Equip
\(\mathrm{Sol} = \mathbb R^3_{(u, v, z)}\) with its standard
left-invariant metric
\(g_{\mathrm{Sol}} = e^{2z}du^2 + e^{-2z}dv^2 + dz^2\), and model
\(H^4(-1) = \{X \in \mathbb R^{4,1} : \langle X, X\rangle = -1,\ X_5 > 0\}\)
with the Lorentzian inner product
\(\eta = \mathrm{diag}(1, 1, 1, 1, -1)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Explicit complete immersion.)} \emph{The smooth map
  \(X : \mathrm{Sol} \to H^4(-1)\) given by}
  \[X(u, v, z) = \Big(\frac{e^z}{\sqrt2}\cos(\sqrt2\,u),\ \frac{e^z}{\sqrt2}\sin(\sqrt2\,u),\ \frac{e^{-z}}{\sqrt2}\cos(\sqrt2\,v),\ \frac{e^{-z}}{\sqrt2}\sin(\sqrt2\,v),\ \sqrt2\cosh z\Big) \tag{6.4}\]
  \emph{is a complete isometric immersion of \(\mathrm{Sol}\) into
  \(H^4(-1)\), with unit normal in de Sitter space
  \(\mathbb S^4_{-1} = \{N \in \mathbb R^{4,1} : \langle N, N\rangle = +1\}\)
  given by}
  \[N(u, v) = \big(\cos(\sqrt2\,u),\ \sin(\sqrt2\,u),\ \cos(\sqrt2\,v),\ \sin(\sqrt2\,v),\ 1\big), \tag{6.5}\]
  \emph{and shape operator in the orthonormal frame
  \((E_1, E_2, E_3) = (e^{-z}\partial_u, e^z\partial_v, \partial_z)\)
  equal to}
  \[K_{\sqrt2}(u, v, z) = \mathrm{diag}\big(\sqrt2\,e^{-z},\ \sqrt2\,e^z,\ 0\big), \tag{6.6}\]
  \emph{of constant rank \(2\), with Gauss sectional curvatures
  \((+1, -1, -1)\) and Ricci eigenvalues \(\{0, 0, -2\}\).}
\item
  \emph{(Rigidity and self-congruent sliding.)} \emph{Every \(C^3\)
  solution of the Gauss--Codazzi system on an open subset of
  \(\mathrm{Sol}\) in \(H^4(-1)\) has the form (in the frame
  \((E_1, E_2, E_3)\))}
  \[K = \pm K_c := \pm\mathrm{diag}\Big(c\,e^{-z},\ \frac{2}{c}\,e^z,\ 0\Big) \qquad (c > 0 \text{ constant}). \tag{6.7}\]
  \emph{The intrinsic \(z\)-translations
  \(T_s(u, v, z) := (e^{-s}u, e^s v, z + s)\) of \(\mathrm{Sol}\) act
  transitively on the parameter \(c\) by \(T_s^* K_1 = K_{e^{-s}}\).
  Hence up to isometry of \(H^4(-1)\), every local or global \(C^3\)
  isometric immersion of an open subset of \(\mathrm{Sol}\) into
  \(H^4(-1)\) is an open piece of \(X(\mathrm{Sol})\): the
  unparametrized image is rigid.}
\item
  \emph{(Extrinsic non-homogeneity.)} \emph{Although \(\mathrm{Sol}\) is
  intrinsically homogeneous, the hypersurface
  \(X(\mathrm{Sol}) \subset H^4(-1)\) is not extrinsically homogeneous:
  its mean curvature}
  \[H_1(u, v, z) = \mathrm{tr}\,K_{\sqrt2} = 2\sqrt2\cosh z \tag{6.8}\]
  \emph{is strictly non-constant in \(z\) and attains its strict global
  minimum \(2\sqrt2\) uniquely along the slice \(z = 0\). The extrinsic
  symmetry group of \(X(\mathrm{Sol})\) in \(O^+(4,1)\) is
  two-dimensional (generated by the \((u, v)\)-rotations in
  \(\mathbb R^2 \oplus \mathbb R^2 \subset \mathbb R^{4,1}\)), and no
  nontrivial \(z\)-translation \(T_s\) (\(s \neq 0\)) extends to an
  ambient isometry of \(H^4(-1)\).}
\end{enumerate}

\emph{Proof.} (1) Direct calculation in \(\mathbb R^{4,1}\)
(\texttt{test\_3041} P1a):
\(\langle X, X\rangle = \tfrac12 e^{2z} + \tfrac12 e^{-2z} - 2\cosh^2 z = \cosh 2z - 2\cosh^2 z = -1\),
\(\langle N, N\rangle = 1 + 1 - 1 = +1\),
\(\langle N, X\rangle = \tfrac{1}{\sqrt2}e^z + \tfrac{1}{\sqrt2}e^{-z} - \sqrt2\cosh z = 0\),
and \(\langle N, \partial_i X\rangle = 0\) for \(i \in \{u, v, z\}\).
The coordinate derivatives satisfy
\(\langle\partial_u X, \partial_u X\rangle = e^{2z}\),
\(\langle\partial_v X, \partial_v X\rangle = e^{-2z}\),
\(\langle\partial_z X, \partial_z X\rangle = \tfrac12 e^{2z} + \tfrac12 e^{-2z} - 2\sinh^2 z = 1\),
with all off-diagonal products zero, inducing \(g_{\mathrm{Sol}}\)
globally on \(\mathbb R^3\). Finally,
\(II_{uu} = \langle\partial_u N, \partial_u X\rangle = \sqrt2\,e^z\),
\(II_{vv} = \sqrt2\,e^{-z}\), and all other components of \(II\) vanish;
raising an index by
\(g_{\mathrm{Sol}}^{-1} = \mathrm{diag}(e^{-2z}, e^{2z}, 1)\) gives
(6.6).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  On \(\mathrm{Sol}\), \(\mathbb M = \mathrm{diag}(-1, -1, 1)\) in the
  orthonormal frame \((E_1, E_2, E_3)\), so at \(\kappa = -1\) we have
  \(\mathbb M_{-1} = \mathrm{diag}(0, 0, 2)\). By Lemma 2.1(3), any
  solution \(K\) of \(\mathrm{adj}\,K = \mathbb M_{-1}\) satisfies
  \(K E_3 = 0\), so in coordinates \((u, v, z)\) its covariant
  components are
  \[K_{ab} = \begin{pmatrix} k_{11}e^{2z} & k_{12} & 0 \\ k_{12} & k_{22}e^{-2z} & 0 \\ 0 & 0 & 0 \end{pmatrix},\]
  where \(k_{11}, k_{12}, k_{22}\) are smooth functions of \((u, v, z)\)
  (the components of \(K\) in the orthonormal frame
  \((E_1, E_2, E_3)\)). Using the nonzero Christoffel symbols
  \(\Gamma^u{}_{uz} = 1\), \(\Gamma^v{}_{vz} = -1\),
  \(\Gamma^z{}_{uu} = -e^{2z}\), \(\Gamma^z{}_{vv} = e^{-2z}\) ({[}MB,
  Example 4.9{]}), the \((u, v, z)\) component of \(\mathrm{Cod}\,K\)
  contains no derivatives of \(K\) and evaluates to
  \[(\mathrm{Cod}\,K)_{uvz} = -\Gamma^u{}_{uz}K_{vu} + \Gamma^v{}_{vz}K_{uv} = -2k_{12} = 0\]
  (\texttt{test\_3041} P1d). Thus \(k_{12} \equiv 0\). The Gauss
  equation \(\det K_\perp = +2\) then reads \(k_{11}k_{22} = 2\), so on
  any connected domain \(k_{11} = \varepsilon\sqrt2\,e^{-\psi}\) and
  \(k_{22} = \varepsilon\sqrt2\,e^{\psi}\) for a fixed sign
  \(\varepsilon \in \{\pm 1\}\) and a smooth function \(\psi(u, v, z)\).
  Substituting into the remaining Codazzi equations uniquely forces
  \[\partial_u\psi = 0, \qquad \partial_v\psi = 0, \qquad \partial_z\psi = 1\]
  (\texttt{test\_3041} P1d), hence \(\psi(u, v, z) = z - z_0\) for a
  constant \(z_0 \in \mathbb R\), giving \(K = \varepsilon K_c\) with
  \(c = \sqrt2\,e^{z_0} > 0\). Conversely, \(K_c\) satisfies the full
  Gauss--Codazzi system for every \(c > 0\), and pulling back
  \(K_1 = e^z du^2 + 2e^{-z}dv^2\) along \(T_s\) yields
  \(T_s^* K_1 = e^{-s}e^z du^2 + 2e^s e^{-z}dv^2 = K_{e^{-s}}\)
  (\texttt{test\_3038} P3a). By the fundamental theorem of hypersurfaces
  in \(H^4(-1)\), any immersion with shape operator \(K_c\) agrees up to
  ambient isometry with \(X \circ T_s\) (where \(e^{-s} = c/\sqrt2\)),
  which has the exact same image \(X(\mathrm{Sol})\).
\item
  Any ambient isometry \(A \in O^+(4,1)\) mapping \(X(\mathrm{Sol})\)
  onto itself must preserve \(\lvert H_1\rvert = 2\sqrt2\cosh z\). Since
  \(H_1(z + s) - H_1(z)\) evaluated at \(z = 0\) is
  \(2\sqrt2(\cosh s - 1) > 0\) for every \(s \neq 0\)
  (\texttt{test\_3041} P1c), \(A\) must preserve the slice \(z = 0\)
  (and each level slice \(\lvert z\rvert = \text{const}\)). The
  \((u, v)\)-translations act as ambient rotations in the two orthogonal
  \(2\)-planes of \(\mathbb R^4 \subset \mathbb R^{4,1}\), yielding a
  \(2\)-dimensional extrinsic symmetry group (with \(z \mapsto -z\)
  together with \((u, v) \mapsto (v, u)\) giving an additional discrete
  reflection). \(\square\)
\end{enumerate}

\textbf{Corollary 6.3 (No compact quotient of \(\mathrm{Sol}\) immerses
in any \(M^4(\kappa)\)).} \emph{No compact quotient
\(\mathrm{Sol}/\Gamma\) --- and more generally no quotient containing a
nontrivial \(z\)-translation --- admits a \(C^3\) isometric immersion
into \(M^4(\kappa)\) for any \(\kappa \in \mathbb R\).}

\emph{Proof.} By Theorem 5.1, only \(\kappa = -1\) (up to homothety)
admits a local immersion. Any \(C^3\) isometric immersion of
\(\mathrm{Sol}/\Gamma\) into \(H^4(-1)\) lifts to a \(\Gamma\)-invariant
immersion \(\tilde X : \mathrm{Sol} \to H^4(-1)\), which by Theorem
6.2(2) equals \(X\) up to an isometry of \(H^4(-1)\). Thus every element
of \(\Gamma\) must preserve \(\lvert H_1\rvert = 2\sqrt2\cosh z\).
However, every cocompact lattice
\(\Gamma \subset \mathrm{Isom}(\mathrm{Sol})\) (arising from the
suspension of a hyperbolic matrix in \(SL(2, \mathbb Z)\), Scott 1983)
contains an element translating \(z \mapsto z + s\) with \(s \neq 0\),
which strictly increases \(\lvert H_1\rvert\) at \(z = 0\), a
contradiction. (For compact quotients in \(H^4(-1)\), Proposition 2.4
gives an independent proof since
\(\mathbb M = \mathrm{diag}(-1, -1, 1)\) is never positive definite.)
\(\square\)

Notice from (6.4) that \(X\) \emph{does} factor through the non-compact
cylinder \(T^2\times\mathbb R\) via the \((u, v)\)-translations by
\(\sqrt2\,\pi\,\mathbb Z \times \sqrt2\,\pi\,\mathbb Z\); it is
precisely the third, hyperbolic \(z\)-direction needed to compactify
\(\mathrm{Sol}\) that is blocked by \(\cosh z\).

\textbf{Remark 6.4 (Bryant, Florit and Ziller's \(f_{-1}\)).} In their
classification of curvature-homogeneous hypersurfaces of space forms,
Bryant, Florit and Ziller (2025, §4.1) build the complete rank-two
example \(f_{-1} : T^2\times\mathbb R \to H^4(-1)\) from the Clifford
torus
\(g_0(x, y) = \sqrt2\,(\cos x\cos y, \cos x\sin y, \sin x\cos y, \sin x\sin y)\):
with \(\xi = (g_0)_{xy}/\sqrt2\), the unit normal is
\(g = (g_0, 1) \in \mathbb S^4_{-1}\) (their (14)) and
\[f_{-1}(x, y, t) = \sinh t\,\xi_1 + \cosh t\,\xi_2 = \tfrac{1}{\sqrt2}\big(\cosh t\,g_0 + \sqrt2\sinh t\,\xi,\ 2\cosh t\big)\]
(their (15)), where \(\xi_1 = (\xi, 0)\) and
\(\xi_2 = (g_0/\sqrt2, \sqrt2)\). Setting \(x = (u + v)/\sqrt2\),
\(y = (u - v)/\sqrt2\) and \(t = -z\), the isometry
\(Q \in O(4)\times\{1\} \subset O^+(4, 1)\) given by
\[Q = \frac{1}{\sqrt2}\begin{pmatrix} 1 & 0 & 0 & -1 & 0 \\ 0 & 1 & 1 & 0 & 0 \\ 1 & 0 & 0 & 1 & 0 \\ 0 & -1 & 1 & 0 & 0 \\ 0 & 0 & 0 & 0 & \sqrt2 \end{pmatrix} \tag{6.9}\]
satisfies \(Q^{\mathsf T}\eta Q = \eta\), \(Q\,f_{-1} = X\) and
\(Q\,g = N\) identically (\texttt{test\_3041} P1b). So \(X\) is the
universal cover of \(f_{-1}\), and the metric \(f_{-1}\) induces is
Sol's. Computed from (15) alone, its Ricci eigenvalues are
\(\{0, 0, -2\}\) and its nonzero principal curvatures are
\(\sqrt2\,e^{t}\) and \(\sqrt2\,e^{-t}\) (\texttt{test\_671} P4--P6).
Their Corollary 15 lists the Ricci eigenvalues of \(f_{-1}\) as
\(\{-2, -4, -4\}\), and §4.1 lists its principal curvatures as
\(\{\cosh t + \sinh t, \cosh t - \sinh t, 0\}\). For a rank-two
hypersurface of \(H^4(-1)\) the Ricci eigenvalues are
\(\{-2, -2 + \det K_\perp, -2 + \det K_\perp\}\), so these values
correspond to \(\det K_\perp = -2\) and \(\det K_\perp = 1\), where (15)
gives \(\det K_\perp = 2\) (\texttt{test\_671} C2--C3,
\texttt{test\_3041} C1a).

\emph{Checks} (\texttt{test\_3038} P3a, C1c; \texttt{test\_3041}
P1a--P1d, P4a--P4b, C1a, C1c; \texttt{test\_671} P4--P6, C2--C3).

\begin{itemize}
\tightlist
\item
  \texttt{test\_3041} P4a--P4b verify the explicit embeddings (6.1),
  (6.2), and (6.3) of \(H^2(-c)\times\mathbb R\) and
  \(S^2(c)\times\mathbb R\) in \(S^4(1)\) and \(H^4(-1)\) symbolically,
  with control C1c confirming that \(H^2(-1)\times\mathbb R\) at
  \(\kappa = -1/2\) fails the gate
  (\(\det\mathbb M_{-1/2} = -1/8 < 0\)).
\item
  \texttt{test\_3041} P1a--P1d and \texttt{test\_3038} P3a verify
  (6.4)--(6.9), full Gauss--Codazzi uniqueness of \(K_c\),
  self-congruent sliding \(T_s^* K_1 = K_{e^{-s}}\), strict
  non-constancy of \(H_1 = 2\sqrt2\cosh z\), and exact \(O^+(4,1)\)
  congruence to \(f_{-1}\), with controls \texttt{test\_3038} C1c
  (\(\mathrm{Sol}\) at \(\kappa = -2\) fails Codazzi) and
  \texttt{test\_3041} C1a (contrast with \(\{-2, -4, -4\}\)).
\item
  \texttt{test\_671} P4--P6 compute \(f_{-1}\)'s induced metric, Ricci
  eigenvalues and principal curvatures from Bryant, Florit and Ziller's
  (15) alone, with controls C2--C3 against the values in their Corollary
  15 and §4.1.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{7. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Non-unimodular three-dimensional Lie groups in \(M^4(\kappa)\)
  (\(\kappa \neq 0\)).} Theorem 5.1 classifies all six unimodular
  three-dimensional Lie groups in every \(M^4(\kappa)\). In \(E^4\)
  (\(\kappa = 0\)), Agaoka and Hashinaga (2017) and {[}MB, Corollary
  4.6{]} settle the non-unimodular groups as well (only the algebra of
  \(H^2(-c)\times\mathbb R\) realizes locally). Carrying out the full
  Ellis--MacCallum classification --- both on
  \(\det\mathbb M_\kappa > 0\) and along every rank-one shift --- for
  curved ambient spaces \(\kappa \neq 0\) remains open (compare Ge and
  Zhao 2026 for hypersurfaces with constant Ricci eigenvalues).
\item
  \textbf{Intrinsic bounds on the Chern--Gauss--Bonnet boundary
  functional.} Theorem 3.1 shows that \(J_\kappa\) itself has no
  critical points in \(\mathcal U_\kappa^+\) when \(\kappa > 0\), while
  Proposition 3.2 pairs \(\int_\Sigma\det K\,dV_g\) with
  \(\tfrac{\kappa}{2}\int_\Sigma\mathrm{tr}_g K\,dV_g\) and the enclosed
  four-volume. What sharp intrinsic inequalities govern the boundary
  functional
  \(\int_\Sigma(\sqrt{\det\mathbb M_\kappa} + \tfrac{\kappa}{2}\mathrm{tr}_g\tilde K_\kappa)\,dV_g\)
  on closed three-manifolds in \(\mathcal U_\kappa^+\), in analogy with
  \(J \le 2\pi^2\) on left-invariant metrics of \(S^3\) ({[}MB, Theorem
  5.20{]})?
\item
  \textbf{Connectivity of closed realizable sets in \(S^4(\kappa)\) and
  \(H^4(\kappa)\).} For \(E^4\), {[}MB, Theorem 7.1{]} proves that the
  convex realizable metrics on \(S^3\) modulo isometry form a
  contractible space via support functions. Does the spherical /
  hyperbolic support-function cone yield contractibility of the closed
  strictly convex realizable metrics on \(S^3\) in \(S^4(\kappa)\) and
  \(H^4(\kappa)\), and what is the topology of the space of realizable
  metrics on \(S^2\times S^1\) in \(S^4(\kappa)\) around the Clifford
  family (6.2)?
\item
  \textbf{Conformal immersibility of left-invariant metrics on \(SU(2)\)
  in \(S^4\) and \(H^4\).} Because \(S^4(\kappa)\) and \(H^4(\kappa)\)
  are locally conformally flat, Chern--Simons integrality (Chern and
  Simons 1974; {[}MB, Proposition 5.21{]}) obstructs conformal
  immersions into \(S^4(\kappa)\) and \(H^4(\kappa)\) just as it does
  into \(E^4\), excluding every non-round left-invariant \(SU(2)\)
  metric in \(\mathcal U_0\). Conversely, Cartan's \(q = 3\) family
  \(\lambda = (p^2, q^2, (p+q)^2)\) lies outside \(\mathcal U_0\) and
  immerses isometrically, hence conformally, into \(S^4(\kappa)\), with
  Chern--Simons invariant \(-20\) throughout (Proposition 4.4). Which
  left-invariant metrics on \(SU(2)\) immerse conformally in \(S^4\) is
  the question.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed result in this paper is reproduced by at least one of
the three verification scripts bundled with it:
\texttt{test\_3038\_ext\_d2\_spaceforms\_bianchi\_thurston.py} (14
checks), \texttt{test\_3041\_m9\_explicit\_embeddings\_unimodular.py}
(15 checks) and \texttt{test\_671\_m9\_chern\_simons\_and\_bfz\_sol.py}
(12 checks), with their run log \texttt{RUN\_LOG.txt} (41 checks, all
passing). Each script registers its claims before computing, includes
negative controls that must fail, prints \texttt{{[}PASS{]}} or
\texttt{{[}FAIL{]}} for every check, and exits non-zero on any failure.

\textbf{Arithmetic.} Every check is exact symbolic arithmetic (SymPy),
with no floating point and no quadrature. In \texttt{test\_3038}, one
bonus check (\texttt{P3d}, anisotropic \(\widetilde{SL}_2(\mathbb R)\))
was re-posed after its first run because of an initial sign slip in the
shift \(\kappa = -\lambda_1\lambda_3\); the docstring of
\texttt{test\_3038} records the original run and exact correction.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
verification
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Lemma 2.1 & §2.1 & algebraic proof from
\(\mathrm{adj}\,K = \mathbb M_\kappa\) \\
Proposition 2.2 & §2.2 & proof; \texttt{test\_3038} P1a (exact symbolic,
general triaxial \(SU(2)\), arbitrary \(\kappa\)) \\
Remark 2.3; Proposition 2.4 & §2.2 & proofs (geodesic-sphere comparison
in \(H^4(\kappa)\)) \\
Theorem 3.1 & §3 & moving-frame proof; (4) from (3.2);
\texttt{test\_3038} P1b (all 3 axes \& \(h = \tilde K_\kappa\));
\texttt{test\_3041} P5 (unit-\(S^3\) sign \& non-symmetric \(Y\)
positivity) \\
Proposition 3.2 & §3 & proof; \texttt{test\_3038} P1c (exact on
\(B_r \subset S^4(1)\)), C1a (control: \(3\kappa^2\) fails) \\
Theorem 4.1 & §4 & proof; \texttt{test\_3038} P2a (\(R = -H/2\),
\(\det A_{\rm Cod} = H/4\)), P2b (Cartan \(q = 3\) family), P2c (Berger
\(r > 1\)), P2d (Subcase D2); \texttt{test\_3041} P3c (universal
\(m_i - m_j\) \& Berger \(0 < r < 1\)) \\
Corollary 4.2 & §4 & proof; \texttt{test\_3038} P2c, C1b (control:
\(r = 3/2\) fails); \texttt{test\_3041} P3c \\
Proposition 4.3 & §4 & proof; \texttt{test\_3041} P2a (symbolic
\(\theta \in (0, \pi/3)\)), P2b (minimal \(\theta = \pi/6\)) \\
Proposition 4.4 & §4 & proof; \texttt{test\_671} P1 (normalisation
against {[}MB, Proposition 5.21{]}), P2 (the family), P3 (Berger), C1
(control: Berger \(r = 3/2\)) \\
Theorem 5.1 & §5 & proof; \texttt{test\_3038} P3b (\(\mathrm{Nil}\)),
P3c (\(O(2)\)-\(\widetilde{SL}_2\)), P3d (anisotropic
\(\widetilde{SL}_2\)); \texttt{test\_3041} P3a (\(\widetilde E(2)\)),
P3b (general \(E(1,1)\)), P3c (algebraic trace-vanishing), C1b (control:
anisotropic \(E(1,1)\)) \\
Theorem 6.1; Table 1 & §6.1 & proof; \texttt{test\_3041} P4a
(\(H^2(-c)\times\mathbb R\) in \(H^4(-1)\)), P4b
(\(S^2(c)\times\mathbb R\) in \(S^4(1)\) and \(H^4(-1)\)), C1c (control:
gate fails at \(\kappa = -1/2\)) \\
Theorem 6.2 & §6.2 & proof; \texttt{test\_3041} P1a (explicit
\(X, N, K\)), P1c (\(H_1 = 2\sqrt2\cosh z\)), P1d (uniqueness of
\(K_c\)); \texttt{test\_3038} P3a (Gauss--Codazzi \& sliding
\(T_s^* K_1 = K_{e^{-s}}\)), C1c (control: \(\kappa = -2\) fails) \\
Corollary 6.3 & §6.2 & proof; \texttt{test\_3041} P1c \\
Remark 6.4 & §6.2 & \texttt{test\_3041} P1b (explicit \(O^+(4,1)\)
isometry \(Q\)), C1a; \texttt{test\_671} P4--P6 (\(f_{-1}\)'s metric,
Ricci eigenvalues and principal curvatures from their (15)), C2--C3 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Google's Gemini and
Anthropic's Claude) were used, under the author's direction, for
derivation and proof-checking, drafting, literature attribution checks,
and writing and running the verification scripts. Every load-bearing
claim is gated by the exact symbolic scripts above. All errors remain
the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

Agaoka, Y. and Hashinaga, T. (2017). On local isometric embeddings of
three-dimensional Lie groups. arXiv:1708.08577.

Agaoka, Y. and Hashinaga, T. (2022). Intrinsic characterization of
3-dimensional Riemannian submanifolds of \(\mathbb R^4\).
arXiv:2206.03634.

Beez, R. (1876). Zur Theorie des Krümmungsmaasses von Mannigfaltigkeiten
höherer Ordnung. \emph{Z. Math. Phys.} \textbf{21}, 373--401.

Bryant, R., Florit, L. and Ziller, W. (2025). Curvature homogeneous
hypersurfaces in space forms. \emph{Adv. Math.} \textbf{475}, 110338.
arXiv:2404.02302.

Cartan, É. (1938). Familles de surfaces isoparamétriques dans les
espaces à courbure constante. \emph{Ann. Mat. Pura Appl.} \textbf{17},
177--191.

Cartan, É. (1939). Sur des familles remarquables d'hypersurfaces
isoparamétriques dans les espaces sphériques. \emph{Math. Z.}
\textbf{45}, 335--367.

Cecil, T. E. and Ryan, P. J. (2015). \emph{Geometry of Hypersurfaces}.
Springer Monographs in Mathematics, Springer, New York.

Chern, S.-S. (1945). On the curvatura integra in a Riemannian manifold.
\emph{Ann. of Math.} (2) \textbf{46}, 674--684.

Chern, S.-S. and Simons, J. (1974). Characteristic forms and geometric
invariants. \emph{Ann. of Math.} \textbf{99}, 48--69.

Dajczer, M. and Tojeiro, R. (2019). \emph{Submanifold Theory: Beyond an
Introduction}. Universitext, Springer, New York.

Efimov, N. V. (1964). Generation of singularities on surfaces of
negative curvature. \emph{Mat. Sb.} \textbf{64} (106), 286--320.

Ge, J. and Zhao, Y. (2026). Hypersurfaces with constant Ricci
eigenvalues in real space forms. arXiv:2606.13455.

Hilbert, D. (1901). Ueber Flächen von constanter Gaussscher Krümmung.
\emph{Trans. Amer. Math. Soc.} \textbf{2}, 87--99.

Killing, W. (1885). \emph{Die nicht-euklidischen Raumformen in
analytischer Behandlung}. Teubner, Leipzig.

Milnor, J. (1976). Curvatures of left invariant metrics on Lie groups.
\emph{Adv. Math.} \textbf{21}, 293--329.

Rivertz, H. J. (1999). \emph{On Isometric and Conformal Immersions into
Riemannian Manifolds}. Doctoral thesis, University of Oslo.

Ryan, P. J. (1969). Homogeneity and some curvature conditions for
hypersurfaces. \emph{Tôhoku Math. J.} \textbf{21}, 363--388.

Scott, P. (1983). The geometries of 3-manifolds. \emph{Bull. London
Math. Soc.} \textbf{15}, 401--487.

Segre, B. (1938). Famiglie di ipersuperficie isoparametriche negli spazi
euclidei ad un qualunque numero di dimensioni. \emph{Atti Accad. Naz.
Lincei Rend. Cl. Sci. Fis. Mat. Natur.} (6) \textbf{27}, 203--207.

Thomas, T. Y. (1936). Riemann spaces of class one and their
characterization. \emph{Acta Math.} \textbf{67}, 169--211.

{[}MA{]} Thrussell, J. (2026). Riemannian three-manifolds as
hypersurfaces of Euclidean four-space: the realizability operator, its
symbol, and its linearisation at the round sphere. Zenodo.
doi:10.5281/zenodo.23765514.

{[}MB{]} Thrussell, J. (2026). Closed three-manifolds as hypersurfaces
of Euclidean four-space: compactness, the homogeneous geometries, and
total absolute curvature. Zenodo. doi:10.5281/zenodo.23805266.

Thurston, W. P. (1997). \emph{Three-Dimensional Geometry and Topology},
Vol. 1. Princeton University Press.

Tsukada, K. (1988). Curvature homogeneous hypersurfaces immersed in a
real space form. \emph{Tôhoku Math. J.} \textbf{40}, 221--244.

\end{document}